\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[textwidth=160mm,textheight=249mm,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{cor}[theorem]{Corollary}
\allowdisplaybreaks
\newcommand{\E}{\mathbf E}

\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\supp}{supp}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\mr}{\operatorname{mr}}
\newcommand{\etr}{\exists\R}
\title[Partial preservation of Hilbert distances]{When a positive fraction of distances determines the Euclidean embedding dimension}
\author{Eren Ercan}
\thanks{\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{3 January 2027}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={When a positive fraction of distances determines the Euclidean embedding dimension}}
\begin{document}
\begin{abstract}
Let a connected real analytic manifold of dimension at least two carry a squared
Hilbert distance analytic off the diagonal. Under absolutely continuous
sampling, preserving any positive fraction of pairs in $\R^d$ forces
the whole distance to admit an isometric realization in $\R^d$.
This holds for arbitrary assignments with vanishing errors on the
preserved pairs. At the least dimension the preserved probability
is a sum of squares of agreement masses with rigid motions. We
give a sharp stability law and a quantitative decomposition for
noisy data. For arbitrary Polish input spaces and proper homogeneous
metric targets the maximum is attained, and every measurable selector
from the conditional supports of any optimal randomized assignment
is optimal. On an interval the dimension conclusion holds for
$d\ge2$ with $2d-3$ continuous derivatives across any open stretch
of the diagonal. With one fewer derivative an infinite-dimensional
example preserves half the pairs. Without diagonal regularity, positive
preservation in finite dimension detects finite rank across cuts. We characterize the stationary
spectra and compute sharp densities on the line and for periodic
rational filters. We also give sharp bounds on real trees in terms
of dimension and leaf count, and classify all contractions attaining the bound for full-support laws charging no sphere.
For H\"older paths of exponent strictly between zero and one,
only exponent one half admits positive density. In dimension five
the full contact relation at that exponent can encode arbitrary
finite homotopy types.
\end{abstract}
\maketitle

Let $F$ take values in a real Hilbert space. How much of its distance
matrix can a map into $\R^d$ preserve? Call a pair a \emph{contact}
if its two distances agree. We count contacts between independent
samples, including for arbitrary assignments on increasingly fine
finite data. A contraction is an assignment which increases no distance.

The topology of the parameter space matters even if the distance
is analytic away from coincident points. In dimension at least
two the decisive determinant can be continued past every ordering
of the samples. On a line its continuation is confined by the
order of points. A circle has a related obstruction but no ends.
On a tree the number of available directions at branch points
changes the cost of the independent coordinates. We first develop
rigidity and its stability, then study these different behaviours
on curves and trees. Finally we determine how complicated a single
contact relation can be even at fixed dimension.

\section{A rigidity principle independent of the order of time}

Let $X$ be a connected real analytic manifold of dimension at least
two. Let $F$ be continuous from $X$ to a real Hilbert space and assume
only that
\[
                   G(x,y)=\|F(x)-F(y)\|^2
\]
is real analytic away from $x=y$. Write $r$ for the dimension of
the affine span of $F(X)$, possibly infinite. Call a Borel probability
$\mu$ on $X$ \emph{diffuse} here if every proper analytic zero set in
any connected chart has measure zero. This includes every absolutely
continuous law, by one-variable uniqueness and Fubini in coordinate
boxes. A nonzero analytic function on a connected open subset of $X^a$
likewise has a zero set of $\mu^a$-measure zero. Indeed one covers by
countably many product charts and uses successive one-variable
uniqueness in each manifold argument.

Let $\mu_n\to\mu$ weakly with $\mu$ diffuse. The $\mu_n$ may be
empirical measures. Write $\pi_n$ for the probability that a Borel
map $f_n:X\to\R^d$ preserves the squared distance $G$ within error
$\eta_n\ge0$, for two independent samples from $\mu_n$. We assume
$\eta_n\to0$. No bounds or continuity are imposed on the assignments.

\begin{theorem}[Positive density detects the full embedding dimension]\label{ct-manifold}
If $d<r$, then $\pi_n\to0$ uniformly over all assignments.
If $r\le d$ an isometric realization preserves every pair.

At the critical dimension $d=r\ge1$, identify the affine span
isometrically with $\R^r$. For a single assignment $f$ under $\mu$
the probability of preserving the distance is
\begin{equation}\label{ct-motion}
              \sum_{U}\mu\{x:f(x)=UF(x)\}^2 ,
\end{equation}
summed over the at most countably many Euclidean motions $U$ with
positive agreement mass. The corresponding sets are disjoint
modulo null sets. Almost every preserved pair belongs to one such set.

For the approximate problem in this dimension put
\[
 m=\lim_{\delta\downarrow0}\limsup_n
           \sup_U\mu_n\{x:\|f_n(x)-UF(x)\|\le\delta\}.
\]
Then
\begin{equation}\label{ct-cap}
 \limsup_n\pi_n\le j m^2+(1-jm)^2,\qquad
                j=\lfloor1/m\rfloor ,
\end{equation}
with right side zero at $m=0$. This bound is sharp for every $m$.

The critical-dimension conclusions hold also for $F(x)=x$ in
$\R^r$, for any limit law whose support spans affinely and for
which a polynomial of degree at most two vanishing on a set of
positive mass must vanish on the whole support.
\end{theorem}

In particular almost full preservation forces convergence in
probability to a sequence of single rigid motions composed with $F$,
by applying the bound along every subsequence and shrinking the tubes.
The countable decomposition also applies on a sphere, where generic
point sets in the ambient space would miss the quadratic identity of
the data. For comparison, Connelly, Gortler and Theran
\cite[Theorem~1.1]{CGT} establish generic global rigidity of complete
bipartite graphs at a sharp size threshold. We use a different
criterion, allowing the reference configuration to satisfy polynomial
relations.

\begin{proof}
For independent variables $x_0,\ldots,x_{d+1},y_0,\ldots,y_{d+1}$
take the determinant of
\[
 \big(G(x_i,y_j)-G(x_0,y_j)-G(x_i,y_0)+G(x_0,y_0)\big)_{i,j=1}^{d+1}.
\]
This function is analytic on the open set $x_i\ne y_j$ for all
$i,j$. That set is connected. Removing finitely many points leaves
$X$ path connected, since one may detour in punctured coordinate
balls. Move all coordinates one at a time to distinct auxiliary
points missing both configurations, then to their destinations.
If $d<r$ the determinant is nonzero somewhere, by taking $x_i=y_i$
at affinely independent images and perturbing slightly.

A positive lower bound on $\pi_n$ along a subsequence would give
a positive lower bound on the probability of all the cross pairs
being preserved to that accuracy. Indeed duplicating a vertex squares
the conditional success probability given the other vertices, so
Jensen's inequality permits repeated duplication. In the limit the
determinant would vanish with positive probability. To see this
directly, the mixed matrix on a successful sample differs entrywise
by at most $4\eta_n$ from one of rank at most $d$ by polarization.
For every fixed positive error bound the set within that distance
of the closed rank locus is closed. Pass to the weak limit and
intersect down to zero. Coincidences have limiting probability zero,
contradicting analytic uniqueness. This proves the dimension assertion.

For the identity \eqref{ct-motion} we prove slightly more. Take any
finite measure $\nu$ on $X\times\R^r$ with first projection
dominated by $\mu$, and count pairs $((x,z),(y,w))$ with
$\|z-w\|^2=G(x,y)$ under $\nu\otimes\nu$. The same formula holds
with the masses of the graphs $z=UF(x)$ under $\nu$.

First, $F$ in affine coordinates is analytic everywhere. Near any
point use $r+1$ anchors with affinely independent images avoiding
that point, possible by continuity. Subtracting the squared distances
to one anchor from those to the others recovers the coordinates
linearly up to constants. Thus a polynomial of degree at most two
in $F$ vanishing on a set of positive mass vanishes everywhere on
the support, by analytic uniqueness. Also the image of the support
spans affinely. These two facts are all that we use in this part.
Hence every positive-mass subset spans affinely under $F$, and
distinct motion graphs have null intersection.
A point outside such a graph has a null set of neighbors on it,
since agreement of distances would put the reference points on
a proper affine hyperplane after undoing the motion.

Remove all positive-mass motion graphs, a countable collection by
essential disjointness. If the residual measure gave positive mass to
preserved pairs, choose $r+1$ anchors $(y_j,w_j)$ with a positive-mass
common neighborhood by duplication, with $F(y_j)$ affinely independent
by successive sampling. Their images $w_j$ are also affinely
independent. Indeed on the common neighborhood
\[
  2\la z,w_j-w_0\ra =
  2\la F(x),F(y_j)-F(y_0)\ra + b_j
\]
for constants $b_j$. The right sides have independent linear parts
on an affinely spanning set. Thus $z=AF(x)+b$ there.
For each $j$ the identity
$\|AF(x)+b-w_j\|^2=G(x,y_j)$ extends to the whole support, being
quadratic in $F(x)$. Evaluating at $y_j$ in this support gives $AF(y_j)+b=w_j$. The anchor simplex
therefore preserves all distances, so $A$ is orthogonal. This
contradicts removal of its graph. The measure identity follows.

We detail the tightness issue in \eqref{ct-cap}, since the
assignments can escape to infinity in several different directions.
Restrict first to $F$-images of norm at most $R$ with boundary of
zero mass, losing at most twice the tail probability. Pass to a
subsequence giving the upper limit, and use the restricted graph
measures of $(x,f_n(x))$. The first projections are uniformly tight
and all successful pairs have second coordinates within $2R+1$ for
large $n$.

For any residual sequence let $\beta$ be the upper limit of the
largest mass in a ball of radius $2R+1$ in the second coordinate.
The residual contribution is at most $\beta$. If $\beta>0$, translate
such balls of mass at least $\beta/2$ to the origin on a subsequence
and pass to a weak limit on $X$ times the one-point compactification
of $\R^r$. Its finite part $\nu$ has mass at least $\beta/2$, and
its first projection is dominated by $\mu$. Cut out balls of radii
tending to infinity sufficiently slowly that the extracted measures
converge weakly to $\nu$ on $X\times\R^r$. Indeed use increasing
continuity radii for $\nu$ and wait successively for convergence of
the restricted measures at each fixed radius, in a metric for weak
convergence. Pairs joining this part to its complement have
vanishing success mass by tightness and the fixed bound $2R+1$.
The extracted part contributes at most the mass of preserved pairs
under $\nu\otimes\nu$, by weak convergence and closedness at each
fixed tolerance. Every motion graph under $\nu$ has mass at most
$m$, by the lower bound for open tubes under weak convergence,
undoing the translations and then shrinking the tube.

Iterate on the complement. At each finite stage the sum of all
extracted masses is at most one, so the successive $\beta$ tend
to zero if the procedure continues. The original upper limit for
the restricted problem is bounded by a sum of squares of masses
at most $m$ with total at most one. Filling entries up to $m$
one by one maximizes the sum of squares, giving \eqref{ct-cap}
after $R\to\infty$. For sharpness at $m>0$, partition $\mu$ into the
indicated masses and translate each piece by a distinct fixed vector.
The measure identity gives equality. No shrinking tube can capture
more in the limit: a sequence capturing positive mass has bounded
translation parts by tightness, and the orthogonal group is compact.
For $m=0$ use dilations $f_n=nF$, since $F_*\mu$ has no atoms and
the inverse images of such tubes in the image space have diameter
at most $2\delta/(n-1)$.
\end{proof}

\begin{cor}[Power decay for analytic data]\label{ct-power}
Suppose $G$ is analytic also across the diagonal and $\mu$ is
compactly supported with bounded density in local coordinates.
If $d<r$, the preserved fraction at tolerance $\eta$ under $\mu$
is $O(\eta^c)$ for some $c>0$, uniformly over the assignments.
\end{cor}
\begin{proof}
The determinant in the proof is analytic on the whole product and
has absolute value $O(\eta)$ on successful cross arrays by boundedness.
On the compact sample set its sublevel measure at height $u$ is
$O(u^{c_0})$ for some $c_0>0$. Indeed at each zero some directional
derivative of finite order $a$ is nonzero. Cover by finitely many
boxes where the indicated derivative is bounded away from zero.
On each parallel line the sublevel length is $O(u^{1/a})$ by
divided differences: from a set of length $b$ one can select $a+1$
points separated by $b/(2a+2)$, forcing an $a$th derivative of size
at most $C_a u/b^a$ somewhere between them. Integrate over the other
coordinates. The duplication argument bounds a fixed power of the
success probability by this sublevel measure.
\end{proof}

For instance, in $\R^m$ with $m\ge2$ the distance $\|x-y\|^\alpha$
has zero limiting preservation fraction in every finite dimension
for $0<\alpha<1$. Its square is Hilbertian by the Bernstein integral
of $1-e^{-\lambda\|x-y\|^2}$ against a constant multiple of
$\lambda^{-1-\alpha}d\lambda$, using the Gaussian characteristic
function. A finite-dimensional realization would be analytic by
the anchor argument and its squared increments along a line would
be $O(|t|^2)$, impossible here. For
$G=1-e^{-\|x-y\|^2}$ the power bound applies. The Gaussian
translates have unbounded rank already on a line, by dividing
out a common Gaussian and using independence of exponentials.
Adding row and column terms changes rank by at most two.

\subsection*{A quantitative inverse theorem}

Under a density bound one can see the rigidity on individual noisy
data sets. Let $r=d\ge1$ in Theorem~\ref{ct-manifold}, and suppose
$\mu$ is compactly supported with bounded density in local coordinates.
Let $\nu$ be any joint probability of $(x,z)$ with first projection
$\mu$, allowing arbitrary noise and randomization in the reported
point $z\in\R^r$. In this subsection use $x$ also for $F(x)$ in
affine coordinates. Let $\pi(\eta)$ count squared distances preserved
within $\eta$ between two independent reports and put
\[
 M(s)=\sup_U\nu\{(x,z):\|z-Ux\|\le s\}.
\]
Denote the right side of \eqref{ct-cap} as a function of $m$ by $B(m)$.

\begin{theorem}[Rigid pieces under errors]\label{ct-quant}
There are $C,c>0$ depending only on the reference data such that
\[
                 \pi(\eta)\le B(M(C\eta^c))+C\eta^c
                  \qquad(0<\eta\le1).
\]
In fact there are disjoint measurable pieces each within $C\eta^c$
of a single motion, such that all but at most $C\eta^c$ of the
total pair mass of successful pairs is internal to these pieces.

This also holds for any compactly supported reference law on
$\R^r$ spanning affinely and satisfying the power bound below on
quadratic sublevel probabilities, with the norm taken modulo
polynomials vanishing on the support.
\end{theorem}
\begin{proof}
For polynomials $Q$ of degree at most two, take a coefficient norm
on their restrictions to $F(X)$, quotienting out all identities.
For each unit restriction,
\[
                     \mu\{|Q(x)|\le t\}\le C_0t^\alpha
                  \qquad(0<t\le1)
\]
for some $\alpha>0$ independent of $Q$. Indeed apply the directional
derivative argument of Corollary~\ref{ct-power} to the compact
product of the support and the unit coefficient sphere. It suffices
that the coordinates of $F$ are analytic. For affine polynomials
the norm is equivalent to the ordinary coefficient norm since the
span is full. Decrease $\alpha\le1$ so the sublevel estimate holds
also for the determinant of the reference simplex of $r+1$ sampled
points. Indeed if its magnitude is at most $t$, one of the $r$
successive heights is at most $t^{1/r}$. Conditional on preceding
points use the affine estimate for distance to a hyperplane
containing their span. Thus this step uses only the assumed power
bound in the more general case.

Write $u=\eta^c$ with $c>0$ sufficiently small. Constants in what
follows are independent of $\nu$ and of the restrictions of $\nu$
to measurable residual sets. We work for small $\eta$, since increasing
$C$ handles all larger values. Suppose a residual set has internal
success mass larger than $u$, measured without renormalizing.
By averaging the $(r+1)$st power of its internal degree function,
there are $r+1$ anchors $(y_i,w_i)$ in this set whose common
successful neighborhood in the set has mass at least $u^{r+1}/2$,
and whose reference difference matrix $Y=(y_i-y_0)_{i=1}^r$
has $|\det Y|\ge u^K$ for $K=(r+2)/\alpha$.
Here and below the differences are columns. Indeed the bad simplex
mass is $O(u^{r+2})$ by the sublevel estimate, and Jensen's inequality
gives average common mass at least $u^{r+1}$ when extending degrees
by zero.

Translate the reports so $w_0=0$. All reports in the common
neighborhood and all the $w_i$ are bounded by a fixed constant,
by comparison through one neighbor. Writing $W=(w_i)_{i=1}^r$,
subtraction of the tests gives
\[
                    W^Tz=Y^Tx+b+O(\eta)
\]
on that neighborhood. For every unit vector $v$, $\|Yv\|\ge c_0u^K$
by boundedness and the determinant. Hence
$\|Wv\|+\eta\ge c_1 u^{2K}$ by the affine sublevel estimate on
the neighborhood applied to $\la Yv,x\ra+v^Tb$.
Thus $W$ is invertible and there is an affine approximation
$z=Ax+b'+O(\eta u^{-2K})$. Each quadratic
\[
             \|Ax+b'-w_i\|^2-\|x-y_i\|^2
\]
is $O(\eta u^{-2K})$ there and hence $O(\eta u^{-3K})$ uniformly on
the reference compact set by the quadratic sublevel estimate.
Evaluating at the anchors shows $\|Ay_i+b'-w_i\|\le
C_1\eta^{1/2}u^{-3K/2}$ and that all squared distances between the
transformed anchors differ from the originals by at most the same
order. Polarization gives
$\|Y^T(A^TA-I)Y\|=O(\eta^{1/2}u^{-3K/2})$. Thus $A$ differs from
an orthogonal matrix by $O(\eta^{1/2}u^{-7K/2})$ by singular value
decomposition. Choosing $c<1/(16K)$ puts the entire common
neighborhood within $\eta^{1/4}$ of a motion, restoring the
translation.

Remove this neighborhood as a piece and iterate until the remaining
internal success mass is at most $u$. There are at most $N=2u^{-r-1}$
pieces. We explain how to merge and enlarge them to control
successes between different pieces. If a report $(y,w)$ is farther
than $\eta^{1/8}$ from the motion $U$ of a removed piece, its
successful neighbors in that piece have mass $O(\eta^{\alpha/8})$.
Indeed $w$ is bounded relative to the translation part of $U$ if
there is a neighbor. The affine test
$\|Ux-w\|^2-\|x-y\|^2$ has size $O(\eta^{1/4})$ on neighbors and
linear coefficient norm $2\|w-Uy\|$.

Join motions at coefficient distance at most $\eta^{1/16}$
and take connected components. In different components a report
can be within $\eta^{1/8}$ of both motions only on a set of mass
$O(\eta^{\alpha/16})$ per pair of motions, by applying the affine
estimate to a component of their difference. Discard these ambiguous
reports. Assign every other report in at least one such tube to
its unique component. The original pieces, apart from discarded
reports, keep their assignments. Unaccounted successful pairs have
total mass at most
\[
       u+O(N\eta^{\alpha/8}+N^2\eta^{\alpha/16}),
\]
since pairs between distinct components with one endpoint in an
original piece obey the preceding neighbor bound, and pairs with
neither endpoint in an original piece were already counted in the
residual estimate. Each new piece is within
$O(\eta^{1/8}+N\eta^{1/16})$ of any one motion in its component
on the compact reference set. Taking also
$c<\alpha/(64(r+2))$ gives the assertions, by the sum-of-squares
bound used in Theorem~\ref{ct-manifold}.
\end{proof}

\begin{cor}[Convex pieces in arbitrary codimension]\label{ct-convex}
Let $\Omega\subset\R^m$ be an open convex set with an absolutely
continuous probability, and let $f:\Omega\to\R^d$ be nonexpansive.
Almost every distance-preserving pair lies in a common convex
region of positive measure on which $f$ agrees with an affine
isometric embedding. There are at most countably many maximal such
regions of positive measure, essentially disjoint, and their squared
masses sum to the probability of distance preservation.
\end{cor}
\begin{proof}
Equality on a pair forces affine interpolation along its segment
by strict convexity. At a differentiability point $x$ with a
positive-mass set of successful neighbors, $Df(x)$ is isometric:
the quadratic $\|Df(x)v\|^2-\|v\|^2$ vanishes on a set of
positive Lebesgue measure. All those neighbors and $x$ therefore
agree with one affine isometric embedding. Differentiability holds
almost everywhere by Rademacher's theorem. Each embedding's agreement
set is convex by interpolation, and two distinct embeddings agree
only on a proper affine subspace or nowhere. This proves all claims.
\end{proof}

\section{Attainment and the freedom to choose a representative}

There is a general reason why arbitrary finite samples can be used
to study the best preservation probability. In this section we drop
the analyticity and Hilbert space assumptions altogether.

Let $X$ be Polish with probability $\mu$, let $G:X^2\to[0,\infty)$
be continuous and symmetric with $G(x,x)=0$, and let $Y$ be a
nonempty proper homogeneous metric space. Thus closed bounded balls
are compact and any point may be moved to a fixed origin by an
isometry. This includes Euclidean targets and compact homogeneous
spaces. A randomized assignment has joint law
$\nu(dx,dz)=\mu(dx)\nu_x(dz)$ on $X\times Y$. Put
\[
 P_\eta(\nu)=
  (\nu\otimes\nu)\{((x,z),(x',z')):\,
   |G(x,x')-d_Y(z,z')^2|\le\eta\},\qquad
 V_\eta(\mu)=\sup_{\nu_X=\mu} P_\eta(\nu).
\]
The two reports are sampled independently, also at an atom of $\mu$.
Only the first marginal is prescribed. For comparison, the semi-relaxed
Gromov--Wasserstein problem of \cite{VC} frees one marginal for a
distortion cost. M\'emoli and Needham \cite[Theorem~2]{MN} prove an
equality of infima with two prescribed nonatomic marginals for
finite-power distortion. Here we optimize the probability of equality
itself and can describe the freedom in an optimal kernel.

\begin{theorem}[Every selector is optimal]\label{ct-choice}
The supremum $V_0(\mu)$ is attained. For \emph{every} maximizing
kernel, any Borel choice $f(x)\in\supp\nu_x$ almost everywhere
is a deterministic maximizer. More generally, every kernel with
conditional supports contained in those of a maximizer is optimal.

If $\mu_n\to\mu$ weakly and $\eta_n\to0$, then
\[
                 \limsup_n V_{\eta_n}(\mu_n)\le V_0(\mu).
\]
For the empirical laws of independent samples of law $\mu$,
the best deterministic proportions converge almost surely to
$V_0(\mu)$, simultaneously for all tolerances tending to zero.
\end{theorem}

\begin{proof}
First take any nearly maximizing sequence at $\mu_n,\eta_n$,
passing to a subsequence giving the upper limit. We give details
for the lack of a common bound on the images. For a sequence
$\lambda_n$ of residual submeasures set
\[
  \beta=\sup_{R<\infty}\limsup_n\sup_{z\in Y}
                      \lambda_n(X\times\overline B(z,R)).
\]
Its internal success mass has upper limit at most $\beta$.
Indeed outside a common compact set of first coordinates the
pair mass is uniformly small by tightness. Inside that set $G$
is bounded, and the second points of a successful pair are within
a fixed distance.

If $\beta>0$, pass to a subsequence and move balls of some fixed
radius carrying mass at least $\beta/2$ to the origin. On $X$ times
the one-point compactification of $Y$ (or $Y$ itself if compact)
take a weak limit and retain its finite part $\lambda$, of mass
at least $\beta/2$. Cut out balls increasing to infinity sufficiently
slowly that the extracted submeasures converge weakly to $\lambda$,
as in the proof of Theorem~\ref{ct-manifold}. Success mass between
these balls and the rest tends to zero, by tightness of the
extracted measures and the same compact restriction on $X$.
The upper limit of internal successes is at most $P_0(\lambda)$,
using closedness first at fixed tolerance. Iterate on the remainder.
The extracted limits $\lambda_i$ have total first projection at most
$\mu$, by testing finite sums on nonnegative continuous functions.
Hence the successive $\beta$ tend to zero if extraction continues.
The original upper limit is at most $\sum_i P_0(\lambda_i)$.
Place all the limits together in $X\times Y$, putting any unused
first mass at the origin in $Y$. Cross contributions are nonnegative.
This proves the upper bound and, on taking constant first law and
zero tolerance, attainment.

Let $\nu$ attain the maximum. The following local operation is
decisive. On a measurable part of the first space, transfer conditional
mass from one set of reports to another, preserving total conditional
mass, with a signed change $\Delta$ of bounded density relative to
$\nu$. Assume that no point in the positive part can succeed against
a point in the negative part, up to product null sets. Provided
$\nu+\Delta\ge0$, the new law is optimal. Indeed
$P_0(\nu+s\Delta)$ is quadratic in $s$ with nonnegative quadratic
coefficient, since the two unlike terms vanish. Zero is an interior
maximum on the feasible interval by the bounded density. The
quadratic must be constant.

Take any indicated choice $f$ and $\epsilon>0$. Partition $X$
into countably many Borel pieces on each of which
$G(x,x')<\epsilon^2/16$ and
$d_Y(f(x),f(x'))<\epsilon/8$. Use continuity at the diagonal,
second countability and separability of $Y$. Refine by a positive
lower bound $1/j$ for
$\nu_x(B(f(x),\epsilon/8))$, possible almost everywhere.
On one piece move all mass at distance greater than $\epsilon$
from $f(x)$ to the normalized conditional law inside that small ball.
This change has bounded density and the two parts cannot succeed
against each other, by the triangle inequality. Repeat separately
on each piece. Finite stages are optimal, and the limit in total
variation is optimal because the pieces are disjoint. The resulting
law is within $\epsilon$ of the graph in each fibre. As $\epsilon$
decreases to zero these laws converge weakly to the graph law by
bounded convergence on continuous tests. Closedness gives optimality.
Borel choices exist, for instance by successively taking the first
open ball of positive conditional mass from a countable base,
with closure in the preceding ball and diameter tending to zero.

At every atom of $\mu$ the optimal conditional law is a point mass.
Otherwise replace the law at this atom
by a point chosen at random according to that law. The mean cross
contribution stays fixed and the internal contribution increases
strictly, a contradiction.

Let $\kappa$ be any kernel supported as in the statement.
Off the atoms partition the first space into pieces of mass at most
$\delta$. Independently for each piece draw a uniform random number
and use it to sample $\kappa_x$ simultaneously at all points in
the piece. Such a measurable sampling function follows by a Borel
embedding of $Y$ in $[0,1]$ and the inverse distribution function.
Keep the atoms fixed. Almost every resulting map is a selector
by Fubini. Its expected success differs from that of $\kappa$ by
at most $\delta$, the mass of pairs in the same nonatomic piece.
Let $\delta\downarrow0$.

Finally empirical laws converge weakly almost surely, giving the
upper bound. Use one fixed optimal selector for the lower bound.
Its empirical fraction at zero tolerance converges almost surely:
the variance is $O(1/n)$ by counting overlapping index pairs,
which gives convergence along squares, and the intervening fractions
differ by $O(1/\sqrt n)$. The two bounds are independent of the
choice of vanishing tolerances.
\end{proof}

For Euclidean data there is also a description of the successful
relation for every assignment.

\begin{cor}[Countably many types of reports]\label{ct-types}
Suppose $G(x,y)=\|F(x)-F(y)\|^2$ with $F$ taking values in
$\R^r$, and $Y=\R^d$. For any joint law the reports $(x,z)$
admit a countable measurable partition such that on each product
of two parts, including a part with itself, almost every pair
succeeds at zero tolerance or almost every pair fails.
\end{cor}
\begin{proof}
Lift a report to
$(1,F(x),z,\|F(x)\|^2-\|z\|^2)$. Equality of the distances is
orthogonality of the lifts for the symmetric bilinear form
\[
       a b'+a'b-2\la u,u'\ra+2\la v,v'\ra
\]
in coordinates $(a,u,v,b)$. Split their law first over all
positive-mass lines, then all planes of positive residual mass,
and so on in increasing dimension. At each step the subspaces
overlap only in null sets, hence are countably many. Each part
charges no proper linear subspace of its span. For two parts with
orthogonal spans every pair succeeds. Otherwise almost every vector
of the first part induces a nonzero form on the second span,
which vanishes there with probability zero.
\end{proof}

\section{The sharp number of derivatives on an interval}

On an interval, the two orders of a pair are different components
of the set of distinct pairs. A finite amount of regularity suffices
to join them. We state the threshold for the squared distance.

\begin{theorem}[Sharp differentiability threshold]\label{ct-smooth}
Let $I$ be a nondegenerate real interval, $F:I\to\mathcal H$
continuous into a real Hilbert space, and
$G(s,t)=\|F(s)-F(t)\|^2$ analytic for interior $s<t$. Let $d\ge2$.
Suppose $G$ is $C^{2d-3}$ across the diagonal over some nonempty
open subinterval. If a positive fraction of distances can be
preserved in $\R^d$ then the whole set $F(I)$ lies in an affine
$d$-plane or a smaller one. Here positive fraction includes positive
upper limit at vanishing tolerance under weak convergence to
\emph{any} nonatomic probability on $I$, with arbitrary assignments.
The sampling law need give no mass to the smooth subinterval.

It suffices that at each $(t,t)$ for a set of $t$ accumulating in
the interior, $G$ admit one Taylor expansion through order $2d-3$
with little-oh remainder valid from both sides.
The conclusion fails for $C^{2d-4}$ for every $d\ge2$, even with
stationary increments and a contraction preserving half the pairs.
For $d=1$ no smoothness on the diagonal is needed.
\end{theorem}

\begin{proof}
By Theorem~\ref{ct-choice} we can use a single Borel map $f$ with
positive success probability. Work on the interior $J$ of $I$.
There are separated open intervals, the first to the left of
the second, on whose product successes have positive mass.
By duplication, the determinant of order $d+1$ of the mixed array
\[
        G(s_i,t_j)-G(s_i,t_0)-G(s_0,t_j)+G(s_0,t_0)
\]
vanishes on a set of positive product measure, since on a successful
array its entries are inner products times $-2$. The one-variable
identity theorem and Fubini imply vanishing identically on
$\max s_i<\min t_j$ by analytic continuation. Let $a\le d$ be
the largest size of a nonzero mixed minor there, with $a=0$
allowed. Every open rectangle separated in this order gives
the same $a$, by the same identity theorem.

There is an analytic extension $G^+$ from $s<t$ to $J^2$ of
the form
\begin{equation}\label{ct-twojets}
 G^+(s,t)=A(s)+B(t)-2\sum_{i=1}^a u_i(s)v_i(t).
\end{equation}
Indeed take a compact interval in $J$, and an invertible mixed
minor of size $a$ with all its $s$ anchors to the left and its
$t$ anchors to the right. Border the minor by a row at $s$ and
a column at $t$. Its zero determinant for $s<t$ expresses the
mixed entry by the row, inverse minor and column. All these
functions extend analytically to a neighborhood of the compact
interval in their respective variables. For $a=0$ use the zero
mixed entry directly. The extensions agree on overlaps by uniqueness,
giving the extension on the full square. The global form follows
also by taking one fixed minor in the extended kernel, since the
bordered identities extend to all orders of the arguments.
Continuity gives $G^+(t,t)=0$.

On the initial rectangle the success test now has finite separated
rank, by \eqref{ct-twojets} and expansion of $\|f(s)-f(t)\|^2$.
The linear partition argument of Corollary~\ref{ct-types}, applied
to the two lists of functions separately and the bilinear pairing
between them, gives sets $S,T$ of positive mass on which the entire
product succeeds. Indeed one may retain just the points whose
lists lie in the two orthogonal subspaces. Discard null subsets so
the affine spans of the two images are their essential affine spans.
Let $U,V$ be the direction spaces of these spans. The inner product
between $U$ and $V$ has rank $a$. This follows by mixed differences
on $S\times T$, whose rank is still $a$ by analytic uniqueness.

Suppose $\dim U=a$. Translate the reports so that $f(S)\subset U$.
Subtracting the distance equations at $a+1$ anchors of $T$ with
affinely independent projections onto $U$ recovers $f(s)$ on $S$
as an analytic function $X(s)$ on all of $J$, using $G^+$.
For each $t\in T$ the identity
\[
                G^+(s,t)=\|X(s)-f(t)\|^2
\]
extends to every $s\in J$. At $s=t$ this forces $f(t)=X(t)$.
Continuation in $t$ gives $G^+(s,t)=\|X(s)-X(t)\|^2$ everywhere.
This proof includes $a=0$ with the constant report. The same holds
interchanging the two sets. In these cases the global affine rank
is at most $a$ by polarization.

Otherwise $\dim U,\dim V\ge a+1$. Since $\dim(U\cap V^\perp)
=\dim U-a$, necessarily
\[
                            a+2\le d .
\]
This already proves the scalar assertion. For $d\ge2$ suppose
$G$ has the indicated smoothness. Write
$D(s,t)=G^+(s,t)-G^+(t,s)$. Its derivatives through order $2a+1$
vanish on the given diagonal interval. In the variant with Taylor
expansions, equality with the two analytic expansions on the two
open half-planes identifies their jets there at each specified
point. Analyticity along the diagonal gives the same vanishing. The mixed derivative
$\partial_s\partial_t D$ has separated rank at most $2a$.
If its rank is $b>0$, write it as
$\sum_{i=1}^b h_i(s)k_i(t)$ with independent analytic $h_i$.
The diagonal conditions give
\[
              \sum_{i=1}^b h_i^{(j)}(t)k_i(t)=0
                             \qquad (0\le j<b).
\]
The Wronskian is nonzero on an open subinterval. Indeed change
basis so the Taylor series at one interior point have distinct
orders of vanishing. The leading Wronskian coefficient is then
a nonzero multiple of a Vandermonde determinant in these orders.
This forces every $k_i$ to vanish identically. Thus the mixed
derivative is zero in all cases, including $a=0$. By antisymmetry
$D(s,t)=h(s)-h(t)$ and the first derivative condition forces
$h$ constant. Now $G=G^+$, whose mixed rank is $a$. By polarization
every finite anchored Gram matrix has rank at most $a$, and
continuity includes the endpoints.

For sharpness put $j=d-2$. For $j=0$ take $G(s,t)=|s-t|$, with
two orthogonal square-root rays at a median. For $j>0$ take
$G(s,t)=g(|s-t|)$ with
\[
        g(v)=\int_\R
             \frac{2(1-\cos(v\xi))}{\xi^2(1+\xi^2)^j}
                           \,\frac{d\xi}{2\pi}.
\]
This is the squared Hilbert distance of the functions
$(e^{it\xi}-1)/(i\xi)$ with spectral weight
$(1+\xi^2)^{-j}\,d\xi/(2\pi)$, taking the real inner product.
Distinct nonzero times give independent vectors by independence
of exponentials, and the same argument works after a translation.
Differentiation under the integral gives $C^{2j}$. On the positive
half-line $g''$ is $e^{-v}$ times a polynomial of degree $j-1$,
by the residue at $i$ of the Fourier integral, whose top coefficient
is nonzero since the pole has order $j$. Hence $g$ has only
a linear trend, a constant and this exponential with polynomial
coefficient of degree $j-1$. Theorem~\ref{ct-law} below gives
cross preservation at one cut by a contraction in $j+2$ dimensions.
A median cut gives the asserted fraction.
\end{proof}

\section{Two questions about equality}

Suppose that $0<\alpha<1$ and that $f$ maps a subset of the line into $\R^d$ with
\[
                   \|f(t)-f(s)\|\le |t-s|^\alpha .
\]
A \emph{contact} is an unordered pair of distinct times attaining equality. We ask how many contacts there can be, and which sets of pairs can be the full contact relation. Even for two clusters of times the answers depend sharply on the exponent.

One origin of the question is the transport of differences of marginals. In the two-score case of the area duality in \cite[Theorem 1]{E}, a minimizing transport coupled jointly invariantly with a maximizing potential lies on contacts of a scalar half-H\"older path after normalization. Indeed $U_1+U_2=0$ there, and the contact relation is $U_1(z_2)-U_1(z_1)=4\sqrt{|z_2-z_1|}$ for the two transport coordinates. In the scalar case two contact intervals cannot strictly interlace, by the strict concavity of the square root and the oriented potential inequality. For $a<b<c<d$, equal orientations on $[a,c]$ and $[b,d]$ would bound the sum of their two square roots by $\sqrt{d-a}+\sqrt{c-b}$, and opposite orientations by $\sqrt{b-a}+\sqrt{d-c}$. Both bounds are impossible. Here we consider Euclidean paths, allowing the maximizing direction to vary with the pair. We will use the information in four squared defects at a time.

For any set $T$ of $n$ distinct real numbers let $e_{\alpha,d}(T)$ be the largest number of contacts on $T$. One may require that $f$ be defined on the entire interval spanned by $T$. Indeed interpolate linearly. To check the bound at two intermediate times, round both times to adjacent mesh points using one common uniform variable and the barycentric probabilities. The rounded times stay ordered. Jensen's inequality for the norm followed by concavity of $x^\alpha$ proves the bound.

\begin{theorem}[Sharp density]\label{ct-density}
Uniformly in the choice of $T$ as $n\to\infty$,
\[
 \lim_{n\to\infty}\frac{e_{\alpha,d}(T)}{\binom n2}
       =\begin{cases}
          \displaystyle 1-\frac{1}{1+\lfloor d/2\rfloor},&\alpha=1/2,\\
          0,&\alpha\ne1/2 .
         \end{cases}
\]
Away from $1/2$ one has $e_{\alpha,d}(T)=O_d(n^{2-1/(d+2)})$. The same displayed fractions give the largest probability of contact at two independent times with any common nonatomic probability law on a compact interval, for a single path on that interval.
\end{theorem}

For general stationary squared distances, Theorems~\ref{ct-analytic}
and~\ref{ct-law} give the spectral criterion and dimension formula.
Theorems~\ref{ct-general} and~\ref{ct-robust} treat nonstationary kernels and approximate preservation.
Theorems~\ref{ct-loop} and~\ref{ct-looplaw} concern periodic time,
and Theorem~\ref{ct-tree} treats real trees.
Theorems~\ref{ct-path} and~\ref{ct-product} give the global topology
of marked paths and Theorem~\ref{ct-rigid} classifies maximizing
half-H\"older paths.

The finite upper bounds follow from two distinct obstructions to a complete set of contacts. One is rank of a mixed difference of the time kernel. The other involves the number of directions used by an interior block of times. At exponent $1/2$ the mixed difference vanishes. This permits a second use of rank.

Work in the unit ball of the H\"older norm on paths based at zero, taking the seminorm of increments as the norm. A \emph{stratum} consists of all paths having one specified full contact relation, including the requirement of strict inequality on every unlisted pair.

\begin{theorem}[Universality of exposed points]\label{ct-univ}
In $\R^5$ the following assertions hold for half-H\"older paths, both on equally spaced finite meshes and on $[0,1]$.
\begin{enumerate}
\item For the patterns of Theorem~\ref{ct-rank} below, deciding whether the specified contact stratum is nonempty is $\etr$-complete. Each consists of two stars covering the domain and prescribed additional pairs at rational times. Every member is exposed.
\item For every finite simplicial complex with nonempty realization there is a stratum containing a retract homotopy equivalent to that complex. On the interval the retraction works in both the uniform and the half-H\"older norm topology.
\item For every real algebraic number $\xi$ there is a nonempty stratum such that the coordinates of every member at the finitely many specified times generate a field over $\mathbb Q$ containing $\xi$.
\end{enumerate}
\end{theorem}

For example, in the second assertion a stratum can have any finite complex's integral cohomology ring as a ring retract. The proof exhibits the entire affine realization space of a polytope, with a fixed frame, as a retract.

We use the finite Lipschitz ball criterion of Bredies, Chirinos Rodriguez and Naldi \cite[Theorem 2]{BCN} in the strictly convex setting, giving the short exposure argument we need. The rank of nonnegative sign patterns and its relation to polytopes are studied in \cite{Fang}. For the slack realization model see \cite{Slack}. The source of universality is Richter-Gebert's four-dimensional theorem \cite{RG}. Our construction converts all prescribed signs into equalities and strict inequalities of a single path on a fixed clock. In particular it must control pairs on the same side of the two stars as well as pairs between them.

\section{Separated times and the rank of a mixed difference}

Write $g$ for a bound on squared distances, so $g(h)=h^{2\alpha}$ in Theorem~\ref{ct-density}. For $s_0<s_1<\cdots<s_m<t_0<t_1<\cdots<t_m$ put
\[
 K_{ij}=g(t_j-s_i)-g(t_j-s_0)-g(t_0-s_i)+g(t_0-s_0),
                          \qquad 1\le i,j\le m.
\]
If every cross pair is a contact, polarization gives
\begin{equation}\label{ct-mixed}
            K_{ij}=-2\la f(s_i)-f(s_0), f(t_j)-f(t_0)\ra .
\end{equation}
In particular $\rk K\le d$.

\begin{lemma}[Separated rank]\label{ct-kernel}
Suppose that $g''(x)=\pm\int_{(0,\infty)} e^{-\lambda x}\,d\mu(\lambda)$ for $x>0$ with a positive measure and finite integrals. Write $r$ for the number of support points, allowing zero and infinity. Then $\rk K=\min(m,r)$.
\end{lemma}
\begin{proof}
Up to a common sign the entries are integrals of
\[
      (e^{\lambda s_i}-e^{\lambda s_0})
      (e^{-\lambda t_0}-e^{-\lambda t_j})
                         \quad\text{against }\lambda^{-2}d\mu(\lambda)
\]
by two integrations. For $l\le m$ consider the determinant of the first $l$ rows and columns. Expanding and symmetrizing, it equals up to sign the integral over $0<\lambda_1<\cdots<\lambda_l$ of the product of the two corresponding evaluation determinants, against the product measure. All terms are absolutely integrable by the separate entry integrals. Each determinant has fixed nonzero sign there. For the first, append the column of evaluations at zero and restore the row indexed by $s_0$ to obtain the exponential evaluation determinant. It is nonzero since a nontrivial combination of $l+1$ exponentials of distinct real rates has at most $l$ distinct zeros, by division by one exponential, differentiation and induction. The same proof applies to the second, and the parameter chamber is connected. The integral is nonzero if $l\le r$. Finite supports give the reverse rank bound by the outer product formula.
\end{proof}

\begin{proof}[Theorem~\ref{ct-density} for $\alpha\ne1/2$]
Writing $\beta=2\alpha$, the absolute second derivative is $|\beta(\beta-1)|x^{\beta-2}$, a positive multiple of the Laplace transform of $\lambda^{1-\beta}d\lambda$. Lemma~\ref{ct-kernel} excludes two separated groups of $p=d+2$ times in complete contact. Across the median of $n$ times, the number of contacts is $O_p(n^{2-1/p})$ by the K\H ov\'ari--S\'os--Tur\'an count \cite{KST}. Indeed the sum of $\binom{d_i}{p}$ over the degrees on the left is at most $(p-1)\binom np$ by counting common neighbors. Convexity or H\"older's inequality gives the estimate. Bisect each half recursively and sum the resulting geometric bound to get the same estimate on all pairs. Taking $n$ independent times and averaging proves the zero probability assertion.
\end{proof}

\section{The density law for Bernstein functions}

Consider the full class of nonzero Bernstein functions vanishing at zero, in their integral representation
\begin{equation}\label{ct-bern}
   g(x)=b x+\int_{(0,\infty)}(1-e^{-\lambda x})\,d\nu(\lambda),
   \qquad b\ge0,\qquad \int (1\wedge\lambda)\,d\nu(\lambda)<\infty ,
\end{equation}
where $\nu$ is positive. We count equality pairs for $\|f(t)-f(s)\|^2\le g(|t-s|)$. Write $r=\#\supp\nu$, possibly infinite, and $\epsilon=\ind_{\{b>0\}}$.

\begin{theorem}[Dimension cost of a complete family of contacts]\label{ct-cost}
For $q\ge2$ put
\[
                 D(q)=(q-1)r+q+\epsilon(q-2).
\]
If $d\ge D(q)$, any interval split into $q$ successive nondegenerate subintervals admits a path in $\R^d$ with all pairs from different subintervals in contact, except coincident times. If $d<D(q)$, there is an integer $L$ depending only on $r,d$ such that even $q$ separated groups of $L$ times with all cross pairs in contact are impossible.

Consequently the two sharp fractions in Theorem~\ref{ct-density}, on arbitrary meshes and for any common nonatomic law, are both $1-1/k$ for the largest $k\ge2$ with $D(k)\le d$, taking $k=1$ if there is none.
\end{theorem}

For a finite mesh the lower bound uses a separate ray for the part of each subinterval invisible at its endpoints. The upper bound will show why the directions carrying the exponential terms cannot replace those rays. In particular any infinite support forbids positive density in finite dimension. With just one exponential and zero drift the cost of $q$ intervals is $2q-1$. An arbitrarily small positive drift raises it to $3q-3$. For the square-root distance it is $2q-2$.

\begin{proof}[The upper bound on the number of groups]
When $r>d$, Lemma~\ref{ct-kernel} with $d\mu=\lambda^2d\nu$ excludes two separated groups of size $d+2$. Suppose henceforth $r\le d$ and write $a_\lambda>0$ for the masses of $\nu$. Take $L=10(1+r)^2+2$. For each group $i$ let $A_i$ denote the linear span of the differences of its images. For $i>1$,
\begin{equation}\label{ct-span}
        \dim\big(A_i\cap (A_1+\cdots+A_{i-1})\big)\le r .
\end{equation}
Indeed the matrix of pairings of differences inside group $i$ with differences inside earlier groups has rank at most $r$. By \eqref{ct-mixed} the rows and columns factor through the $r$ exponential terms, with the same factors on group $i$ for all earlier groups. The orthogonal projection of $A_i$ on the previous sum therefore has rank at most $r$.

We claim that the first and last spans have dimension at least $r+1$, and each interior span at least $2r+1+\epsilon$. For a fixed group let $s$ vary over its times and regard the coordinate functions of $f(s)$ modulo constants as a space of functions on these $L$ points. Their span has dimension $\dim A_i$. If a later group is present, the span contains all $e^{\lambda s}$ modulo constants. Subtract the contact equations to two different later points and vary the pair. The coefficients of $e^{\lambda s}$ span $\R^r$ by the exponential evaluation argument of Lemma~\ref{ct-kernel}. Likewise an earlier group gives all $e^{-\lambda s}$. In an interior group, subtraction of one left equation from one right equation now gives $s$ modulo constants if $b>0$, since the drift changes slope.

These functions are linearly independent modulo constants. We use the elementary fact that for distinct real exponents $\gamma$ a nonzero sum of $p_\gamma(s)e^{\gamma s}$ with polynomial coefficients has fewer than $\sum_\gamma(1+\deg p_\gamma)$ distinct zeros, omitting zero coefficients. Divide by one exponential and differentiate sufficiently often to eliminate its polynomial, then use Rolle's theorem and induction.

At least one further dimension is needed. Otherwise $f(s)$ is a vector combination of precisely the functions just found and a constant. If $r>0$, take the largest rate $\lambda_*$ and the positive sign when there is a later group, the negative sign otherwise. The corresponding vector coefficient is nonzero. Thus in
\[
             \|f(s)-f(t)\|^2-g(|s-t|)
\]
for one external time $t$, the term with rate $\pm 2\lambda_*$ has strictly positive coefficient. The expression cannot vanish on the group. Indeed its exponents come from pairwise sums of $0,\pm\lambda$ (including repeats), each of polynomial degree at most two, so the zero bound is less than $L$. If $r=0$ the end groups cannot be constant by strict increase of $g$, and the interior groups cannot be affine because the squared norm would contribute a nonzero quadratic term. This proves the claim.

Adding the dimensions and subtracting the $q-1$ intersection bounds in \eqref{ct-span} gives
\[
 d\ \ge\ 2(r+1)+(q-2)(2r+1+\epsilon)-(q-1)r=D(q).
\]
\end{proof}

\begin{proof}[Construction attaining the dimension bound]
On an interval $[a,z]$ take the orthogonal direct sum of the following Hilbert space paths. For the drift, if present, use $\sqrt b\,\ind_{[a,t]}$ in $L^2[a,z]$. For each atom use $\sqrt{a_\lambda/2}\,w_\lambda(t)$ in a separate copy of $L^2(\R)$, with
\[
            w_\lambda(t)(x)=\sqrt{2\lambda}\,e^{-\lambda(t-x)}\ind_{\{x\le t\}} .
\]
Its unscaled inner product kernel is $e^{-\lambda|t-s|}$. The squared increments of the direct sum $F$ are $g(|t-s|)$.

At the $q-1$ interior cuts retain the span of the vectors $w_\lambda$ there, separately for each $\lambda$. For the drift retain the indicators of the $q-2$ interior subintervals, and translate the drift path to zero at the first cut. Denote by $\Pi$ the orthogonal projection onto the combined retained space, of dimension at most $(q-1)r+\epsilon(q-2)$. We use $F$ for the translated path as well.

The residuals $R(t)=(I-\Pi)F(t)$ are orthogonal across different subintervals and vanish at the cuts. For the drift this follows from disjoint support. For an exponential component and a separating cut $c$ one has
\[
     \la w_\lambda(s),w_\lambda(t)\ra
       =\la w_\lambda(s),w_\lambda(c)\ra
        \la w_\lambda(c),w_\lambda(t)\ra,\qquad s\le c\le t .
\]
After removing the line of $w_\lambda(c)$ the two sides are orthogonal. Projecting out the remaining cut vectors preserves that orthogonality since their residuals lie on the respective sides.

Adjoin orthonormal vectors $e_1,\ldots,e_q$ perpendicular to the retained space, and on subinterval $i$ put
\[
                       f(t)=\Pi F(t)+\|R(t)\|e_i .
\]
Cross distances are unchanged, and within each subinterval the reverse triangle inequality decreases distances weakly. The dimension is at most $D(q)$.
\end{proof}

\begin{proof}[Densities and completion of Theorem~\ref{ct-density}]
Set $q=k+1$. A complete $q$-partite contact graph with $qL$ points in each part would contain $q$ ordered separated groups of $L$ points. Choose the part whose $L$th time comes first, keep its first $L$ points, and discard all times up to that cutoff in the other parts. At most $L-1$ points per other part are lost at each step. Iteration contradicts the upper bound just proved. The Erd\H os--Stone theorem \cite{ES} now gives at most $(1-1/k+o(1))\binom n2$ contacts, uniformly in the mesh.

For $k\ge2$ place cuts between nearly equal groups of successive points, or at quantiles dividing the given law into $k$ equal parts. The construction proves the lower bounds. The probability upper bound follows as before by averaging over independent samples. For $k=1$ the constant path suffices. Taking $g(x)=x$ proves the remaining case of Theorem~\ref{ct-density}.
\end{proof}

\section{Which stationary distances admit positive contact density?}

We pass from completely monotone kernels to general Hilbert space
increments. We allow damping, repeated roots, oscillation and lack of
monotonicity. The distinction is now between a rational continuous
spectrum with finitely many lines and all other spectra.

Call $g$ \emph{Hilbertian} here if $g$ is continuous on $[0,\infty)$
and there is a map $F$ from the whole real line to a real Hilbert space
with squared increments $g(|t-s|)$. This includes the variograms
$\E|X(t)-X(s)|^2$ of processes with second-order stationary increments.
For the classical spectral setting see von Neumann and Schoenberg
\cite{vNS}. We require analyticity only on the positive half-line.
Throughout this section count equality in
$\|f(t)-f(s)\|^2\le g(|t-s|)$, including equality at any zeros of
the bound for positive differences.

\begin{theorem}[Spectral criterion]\label{ct-analytic}
Let $g$ be Hilbertian and real analytic on $(0,\infty)$. The following
conditions are equivalent.
\begin{enumerate}
\item Some finite-dimensional path has positive contact probability for
two independent times with a common nonatomic law on a compact interval.
\item The restriction of $g$ to $(0,\infty)$ is an exponential polynomial.
\item The distribution $\frac12(d/dt)^2g(|t|)$ has Fourier transform
consisting of a bounded nonnegative rational density without real poles
and finitely many nonnegative point masses.
\end{enumerate}
If these hold, for every $\delta>0$ there is a finite dimension in
which the optimum is at least $1-\delta$ for every such law. If they
fail, in each fixed dimension the optimal fraction tends to zero on
every sequence of meshes in a fixed compact interval whose empirical
laws converge to a nonatomic law.
\end{theorem}

More precisely, the exponential polynomial has the real form
\begin{equation}\label{ct-spectrum}
 g(t)=a t^2+\gamma t+\sum_{j=1}^h c_j(1-\cos\omega_j t)+L(t)-L(0),
 \qquad L(t)=\sum_{\lambda}p_\lambda(t)e^{-\lambda t},
\end{equation}
where $a,\gamma\ge0$, the $c_j$ are positive, the $\omega_j$ distinct
and positive, the $\lambda$ distinct with positive real parts, and the
nonzero polynomial terms occur with their complex conjugates. Put
\[
 r=\sum_\lambda(1+\deg p_\lambda),\qquad
 b_0=2h+\ind_{\{a>0\}},\qquad \epsilon=\ind_{\{\gamma>0\}} .
\]

\begin{theorem}[Sharp dimension law]\label{ct-law}
Suppose \eqref{ct-spectrum} is Hilbertian. If $r+\epsilon=0$ the optimal
contact probability is one for $d\ge b_0$ and zero otherwise.
If $r+\epsilon>0$, put
\[
 D_g(q)=b_0+(q-1)r+q+\epsilon(q-2),\qquad q\ge2.
\]
Then the optimum is $1-1/k$ where $k$ is the largest $q\ge2$ with
$D_g(q)\le d$, taking $k=1$ if none exists. Both assertions hold for every
nonatomic law on a compact interval, and give the limiting optimal
fraction uniformly over meshes in that interval. For $r+\epsilon>0$ the least dimension
permitting all cross contacts among $q$ consecutive nondegenerate
subintervals is $D_g(q)$.
\end{theorem}

For instance, $g(t)=1-(1+t)e^{-t}$ has $r=2$ and $D_g(q)=3q-2$.
It is Hilbertian by the nonnegative density $2\xi^2/(1+\xi^2)^2$
in the factorization below. The squared exponential variogram
$1-e^{-t^2}$ is Hilbertian by the Gaussian characteristic function
but is not an exponential polynomial. Its optimum is zero in every
finite dimension for every nonatomic time law.

\begin{proof}[Positive probability forces finite translation rank]
Positive probability on separated intervals occurs for some pair of
disjoint ordered open intervals, by countable covering. By repeated
duplication of a vertex, the event of all cross contacts between
two groups of $d+2$ independent samples in these intervals has positive
probability. Indeed fixing every other vertex and replacing the vertex
by two independent copies squares its conditional success probability.

The determinant in \eqref{ct-mixed} of order $d+1$ thus vanishes on
a set of positive product measure. A real analytic function of one
variable vanishing on a set of positive nonatomic measure vanishes
identically. Fubini and induction give the product assertion by
first obtaining identically vanishing slices on a positive measure
set of the other coordinates. Hence the determinant vanishes identically
on the product of the two intervals.

Fixing $s_0,t_0$, the mixed kernel as a function of two arguments
therefore has rank at most $d$. Select a maximal invertible evaluation
minor and use its columns as a basis. Inversion of that minor gives
analytic coefficients in the other variable. Differentiating once
in each argument proves that the translates of $g''$ on the rectangle
span a space of dimension at most $d$. This is the finite-rank
Hankel principle, cf.\ \cite{AC}. For completeness, varying the
translation parameter in the interior and differentiating shows that
all derivatives at one translate lie in this same space, either by
the minor formula or finite differences. Linear dependence gives a
nonzero constant-coefficient differential equation on an interval,
hence throughout $(0,\infty)$ by analyticity. Its solutions are
exponential polynomials by factoring the differential operator over
$\mathbb C$ and integrating successively. Integrating twice gives
the claim for $g$.

The argument applies also to a path defined only on the support of
the law. For a converging sequence of empirical laws, translate each
mesh path to zero at its first point. All graph measures lie in a
common compact set. Any weak limit is supported on a graph, since
the closed distance inequality holds for all pairs in its support
by passing to product measures. The first marginal is the limiting
law. The closed equality condition has probability at least the
upper limit along this subsequence. Diagonal pairs have zero limiting
probability, which proves the mesh assertion by taking a subsequence
realizing the upper limit.
\end{proof}

\begin{proof}[Spectrum and factorization]
Use $\widehat u(\xi)=\int e^{-i\xi t}u(t)\,dt$ and write $G(t)=g(|t|)$.
The triangle inequality along unit steps gives $G(t)=O(1+t^2)$.
For each $s$ the function
\[
 K_s(t)=\tfrac12\big(G(t+s)+G(t-s)-2G(t)\big)
\]
is the inner product of the increments over intervals of length $s$
at separation $t$, hence positive definite and bounded.
Thus $C=G''/2$ is positive definite in the distributional sense,
by passing from $K_s/s^2$ against smooth test functions and their
reflected conjugates.

Suppose first that $g$ is an exponential polynomial. Growth eliminates
positive real exponents and bounds the degree on the imaginary axis
by two. Boundedness of $K_s$ for a choice of $s$ avoiding all harmonic
periods eliminates polynomial factors at every nonzero imaginary
frequency. These comparisons follow by dividing by the largest
exponential growth and highest corresponding power of $t$, since a
nonzero trigonometric sum has positive limiting mean square.
Thus we have \eqref{ct-spectrum} except possibly for added sines and
coefficient signs. The transform of $C$ is a positive distribution,
as follows by testing against squared moduli of Schwartz functions
and approximating nonnegative smooth compactly supported tests
$\phi$ by $|\chi\sqrt{\phi+\delta}|^2$, where $\chi$ is a smooth
compactly supported cutoff equal to one near the support of $\phi$.
Away from the harmonic frequencies and zero the nonharmonic density is
\begin{equation}\label{ct-rational}
 S(\xi)=g'(0+)+\int_0^\infty L''(t)\cos(\xi t)\,dt.
\end{equation}
An added $\sin(\omega |t|)$ contributes, besides its cusp atom in
$C$, a nonzero multiple of $\omega/(\omega^2-\xi^2)$ to the density
off the poles, by first inserting $e^{-\eta |t|}$ and letting
$\eta\downarrow0$. Its sign change with unbounded magnitude at
$\omega$ is impossible. Thus all sine coefficients vanish.
The remaining point masses of $\widehat C$ are $2\pi a$ at zero
and $\pi c_j\omega_j^2/2$ at each $\pm\omega_j$, proving their signs.
The rational function $S$ is bounded and nonnegative everywhere,
with $S(0)=\gamma$. Conversely, inverse transformation of a bounded
rational density without real poles gives a delta term and exponential
polynomials off the origin by partial fractions, using the transform
of $t^m e^{-\lambda t}\ind_{\{t>0\}}$ and its reflection. Integrating
twice proves the converse spectral implication.

Put $D(z)=\prod_\lambda(z+\lambda)^{1+\deg p_\lambda}$. Then
$S(\xi)=|H(i\xi)|^2$ with $H=P/D$ real rational and
$\deg P\le r$. Indeed $S(\xi)|D(i\xi)|^2$ is a nonnegative even real
polynomial of degree at most $2r$. In the variable $z=i\xi$ take
the left-half-plane roots for $P$ and half of each imaginary-axis
multiplicity, which is even. Choose the real scale by evaluation away
from zeros. Take $P=0$ for zero density. This is the elementary scalar
spectral factorization behind finite state representations, cf.\
\cite{HS}. Set $\beta=H(0)$, so $\beta^2=\gamma$.
Let $B$ be supported on $[0,\infty)$ with Laplace transform
$(H(z)-\beta)/z$. The singularity at zero is removable, so partial
fractions give a real combination of the $r$ modes
$t^j e^{-\lambda t}$, $0\le j\le\deg p_\lambda$, on that half-line.

For $0\le t$ define an $L^2(\R)$ vector
\[
 Y_t(u)=\beta\ind_{[0,t]}(u)+B(t-u)-B(-u).
\]
Its Fourier transform in $u$ is
$H(-i\xi)(1-e^{-i\xi t})/(i\xi)$. Plancherel gives, for $v=|s-t|$,
\[
 \|Y_s-Y_t\|^2
 =g'(0+)v+\int_0^v (v-x)L''(x)\,dx
 =\gamma v+L(v)-L(0).
\]
Indeed the autocorrelation of the interval indicator is $(v-|x|)_+$,
paired with $g'(0+)\delta_0+L''(|x|)/2$ by \eqref{ct-rational}.
The other terms in \eqref{ct-spectrum} are realized orthogonally by
$\sqrt a\,t$ and by circles of radii $\sqrt{c_j/2}$ at frequencies
$\omega_j$. This also proves sufficiency of the sign and spectral
conditions for a Hilbert realization, by extending the indicator to
negative times as a signed interval.
\end{proof}

\begin{proof}[Compression at arbitrary cuts]
Work on an interval starting at zero. Retain the $b_0$ line and circle
coordinates. For each of the $q-1$ cuts $c$ retain the real span of
the modes
\[
 (c-u)^j e^{-\lambda(c-u)}\ind_{\{u\le c\}},\qquad
       0\le j\le\deg p_\lambda,
\]
using real and imaginary parts for conjugate pairs. This costs at
most $r$ dimensions per cut. For $\gamma>0$ retain also the $q-2$
indicators of intervals between successive cuts. Translate $Y$ to
zero at the first cut. All cut values now belong to the retained
space. For each cut this space splits orthogonally across that cut,
since restricting any later mode to the earlier half-line gives a
combination of the modes at the cut by the binomial theorem.
Increments from the cut to an earlier point are supported on the
earlier half-line. Increments to a later point restrict there to
the retained modes. Orthogonal residuals from distinct intervals
are therefore perpendicular. Replace each residual by its norm on
a private ray as in Theorem~\ref{ct-cost}. This proves the dimension
bound, including the case $a\gamma>0$, and finishes the equivalence
in Theorem~\ref{ct-analytic} by taking equal-probability intervals.
\end{proof}

\begin{proof}[Sharpness in Theorem~\ref{ct-law}]
Work on a fixed compact interval. We first record a useful replacement
for the zero count with real exponents. In a fixed finite-dimensional
space of real analytic functions on a neighborhood of the interval,
a nonzero function has a uniformly bounded number of distinct zeros.
Otherwise normalize coefficient vectors to norm one in a fixed basis
and take a convergent subsequence. The nonzero limit has finitely many
zeros. Near each, a derivative of some order is bounded away from zero,
uniformly along the subsequence, and Rolle's theorem bounds the local
count. Away from these neighborhoods uniform convergence excludes zeros.

Use this observation throughout for the real and imaginary parts of
all exponential monomials in \eqref{ct-spectrum} with both signs of
the rates, their products and polynomials of degree at most four,
including lower powers at every rate. Distinct exponential monomials
are independent, as is seen by applying powers of the operators
$d/dt-\lambda$ to eliminate one rate at a time. Thus sufficiently many
distinct evaluations in any group detect every identity used below.

Suppose $q$ ordered separated groups are in complete cross contact.
In a fixed group take coordinate functions of $f$ modulo constants,
with span dimension $\dim A_i$ as in \eqref{ct-span}. A later group
forces the following functions into this span by subtracting two
external squared distance equations. The forced list is
\[
 s^\ell e^{\lambda s},\quad 0\le\ell\le\deg p_\lambda,\qquad
 \cos\omega_j s,\ \sin\omega_j s,\qquad s\ \text{if }a>0 .
\]
Complex notation here counts each conjugate pair in real dimension
two. Indeed expansion of $p_\lambda(t-s)$ has a nonsingular
coefficient matrix between the monomials at the two sites. It is
antitriangular with nonzero antidiagonal given by the highest
coefficient times signed binomial coefficients. The trigonometric
blocks are nonsingular by the cosine difference formula and the linear
pairing coefficient is $-2a$. The external functions are independent
modulo constants, proving the assertion. An earlier group forces the
opposite signs of the decaying rates. If $\gamma>0$ and $a=0$,
an interior group gains $s$ by subtracting one left from one right
equation, since the linear terms have opposite signs. Thus the two
end groups cost at least $b_0+r$ each and each interior group costs
at least $b_0+2r+\epsilon$ under $a\gamma=0$.

If $r+\epsilon>0$ each cost must increase by one. Otherwise $f$ on
that group agrees with a vector function made of the displayed modes,
a constant and possibly a linear term. For a fixed external point the
corresponding squared distance identity then holds on the entire real
axis by the zero bound, continuing the chosen branch $t-s$ or $s-t$.
For $r>0$ take the direction of growth of one of the forced signs
and let $\lambda_*$ denote the largest real part of the rates.
Divide the vector function by $e^{\lambda_* |s|}$ times the largest
power of $|s|$ among modes at that growth rate. Its leading
trigonometric sum is nonzero by the span assertion. But the squared
distance identity forces its norm to tend to zero, since the right
side grows with at most the single exponential rate $\lambda_*$
times a polynomial. This contradicts positive limiting mean square.
For $r=0$ and $\gamma>0$ the continued right side is negative just to one
side of the external point, since the continued branch has a positive
first derivative at zero and all remaining terms vanish there to
at least second order.

For $a\gamma=0$ the pairing of each $A_i$ with the preceding sum has rank
at most $b_0+r$, since the same later-site functions suffice for every
earlier group in a mixed difference. Its intersection with that sum
has dimension at most this rank. Subtracting $(q-1)(b_0+r)$ from
the total of the group costs gives $D_g(q)$ when $r+\epsilon>0$.

It remains to treat simultaneous quadratic and linear growth.
Here $s$ has already been counted at both ends, so local function
counts alone lose $q-2$ dimensions. We recover them from the
order of the groups.

In group $i$ take the constant and its forced functions above,
including $s$. Use a real basis for the exponential modes.
For each function choose a linear combination of the point
evaluations which extracts its coefficient on this list.
Applying the combination to the vector values of $f$ gives a
vector for each function. Combinations annihilating the list
give a subspace $W_i\subset A_i$ of dimension at least one by
the strict increase proved above. Moreover all the nonconstant
coefficient vectors are independent modulo $W_i$. Indeed the
forced functions belong to the coordinate span modulo constants,
so any combination annihilating the constants and the coordinates
annihilates the entire list.

For each $i<q$ let $U_i$ be spanned by $W_i$ and the $r$
coefficient vectors of the growing exponential modes of that group.
Set $U_q=W_q$. The $U_i$ are mutually orthogonal.
In fact the inner product of two combinations of mass zero from
distinct groups is minus one half their product applied to the
squared distances. A growing mode on the left pairs only with
a decaying mode on the right. Every $W_i$ is perpendicular to
all $A_j$ for $j\ne i$. Thus
\[
                \dim\bigoplus_i U_i\ \ge\ q+(q-1)r.
\]
Project the coefficient vectors for $s$ and the $2h$ harmonic
functions orthogonally off this sum. This changes each by a
vector of its own $U_i$ only. Denote the projected linear vector
by $v_i$ and the matrix of projected harmonic columns by $T_i$,
scaling each sine and cosine column by $\sqrt{2/c_j}$ at its
frequency $\omega_j$. Let $z_i$ be the original vector for the
constant. For distinct groups the mixed products give
\[
 v_i^T v_j=a,\qquad v_i^T T_j=0,\qquad T_i^T T_j=I_{2h}.
\]
There are also constants $b_i$ such that
\begin{equation}\label{ct-order}
 v_i^T z_j=b_i+\tfrac{\gamma}{2}\operatorname{sgn}(j-i)
 \qquad(j\ne i).
\end{equation}
Indeed $v_i$ is still a combination of mass zero extracting the
linear coefficient, possibly changed on growing modes. Apply it
on the first variable and the constant extractor on the second
to the cross distance identity. The latter kills every exponential
and harmonic product and the mixed quadratic term. The pure
quadratic in the first variable and its squared norm contribute
only to $b_i$. The coefficient of the linear distance term is
$-\gamma\operatorname{sgn}(j-i)$ before division by $-2$.

The Gram matrix of the $v_i$ is
$\operatorname{diag}(\|v_i\|^2-a)+a\mathbf1\mathbf1^T$.
If the diagonal correction has no zero entry its rank is at least
$q-1$. Otherwise the vectors indexed by zero entries coincide,
since they have squared norm and mutual inner product $a$.
Three such indices are impossible. Testing their common vector
in \eqref{ct-order} first against the two extreme constant
vectors shows that all three $b_i$ agree. Testing against the
middle one then gives opposite signs. With one or two zero
entries the nullity is respectively zero or one, by solving the
diagonal equations. Hence the rank is always at least $q-1$.

If the rank is $q-1$, choose two nonzero coefficients of a linear
dependence. At both indices the harmonic columns are perpendicular
to the entire linear span of the $v_i$, by that dependence.
Their cross product is the identity, giving $2h$ further dimensions.
If the rank is $q$, project any two different harmonic blocks off
the linear span. Their cross product changes by a matrix of rank
at most one, since each block pairs only with its own $v_i$.
They give at least $2h-1$ further dimensions. Either way the
complement of $\bigoplus_i U_i$ costs at least $q-1+2h$.
Adding gives $D_g(q)$ also in the mixed case.

If $r+\epsilon=0$, two groups alone require dimension at least $b_0$
and the line and circles suffice for all times. The forbidden
multipartite graph argument of Theorem~\ref{ct-cost} and the cut
construction prove both sharp fractions.
\end{proof}

\section{Finite-dimensional contractions of nonstationary kernels}

There is a more general principle behind the cut construction.
Let $F$ be a continuous map from a compact interval $I$ to a real
Hilbert space, with Gram kernel $K(s,t)=\la F(s),F(t)\ra$.
For an interior cut $c$ write $p(c)$ for the supremum of the
ranks of finite matrices $(K(s_i,t_j))$ with $s_i<c<t_j$.
Call $p=\sup_c p(c)$ the \emph{separated rank}. This quantity
is familiar in the theory of semiseparable matrices, including
Gaussian covariance computations \cite{GP}. It may be finite when
the rank of the whole kernel is infinite.

A contraction here is a path $f$ with
$\|f(s)-f(t)\|\le\|F(s)-F(t)\|$ for all pairs. Its contacts are the
distinct pairs at equality.

\begin{theorem}[Separated rank and contact probability]\label{ct-general}
For any $q-1$ interior cuts $c_1<\cdots<c_{q-1}$ of finite ranks
there is a contraction preserving all norms and all inner products
between different subintervals, in dimension at most
\begin{equation}\label{ct-sum}
                       q+\sum_{j=1}^{q-1}p(c_j).
\end{equation}
The bound $q+(q-1)p$ is best possible for every $p\ge1$, even
if only distances between different subintervals must be preserved.

Suppose also that $K$ is real analytic on $s<t$ in the interior.
Then positive contact probability for some finite-dimensional
contraction under some nonatomic probability on $I$ is equivalent
to $p<\infty$. In dimension $d$, positive probability implies
$p\le d+2$. For finite $p$, probabilities arbitrarily close to
one are achievable in finite dimension for every nonatomic law.
\end{theorem}
\begin{proof}
For a cut $c$ let $P_c$ be orthogonal projection onto the closed
span of the past $\{F(s):s\le c\}$. Put
\[
 M_c=\overline{\operatorname{span}}\{P_cF(t):t\ge c\}.
\]
Its dimension is $p(c)$. Indeed, finitely many projected vectors
are independent precisely when some square matrix of their pairings
against past vectors is nonsingular. Continuity allows strict cuts.
In particular $F(c)\in M_c$. The key compatibility for $c<b$ is
\[
                         P_c M_b\subseteq M_c ,
\]
because $P_cP_b=P_c$. Consequently $M=\sum_j M_{c_j}$ is invariant
under each $P_{c_j}$, including on the earlier summands. Its
orthogonal projection $\Pi$ therefore commutes with all these
projections. At a cut $c_j$ each earlier residual
$(1-\Pi)F(s)$ belongs to the past, while each later residual is
orthogonal to the past since $P_{c_j}F(t)\in M$. Thus residuals
on different subintervals are orthogonal, and at cuts they vanish.
Keep $\Pi F$ and replace each residual by its norm on a ray private
to its subinterval. This preserves norms and cross inner products
and can only decrease distances within a subinterval. It proves
\eqref{ct-sum} and the probability assertion by quantile cuts.

For sharpness take $K(s,t)=\sum_{j=1}^p e^{-j|t-s|}$. The separated
rank is $p$ by exponential independence, and Theorem~\ref{ct-cost}
applied to $g(t)=2\sum_{j=1}^p(1-e^{-jt})$ requires precisely
$q+(q-1)p$ dimensions.

Conversely positive probability gives a separated rectangle of
positive contact probability. The duplication argument in
Theorem~\ref{ct-analytic} produces two groups of $d+3$ independent
times in complete cross contact with positive probability.
On such groups
\[
 K(s_i,t_j)=\la f(s_i),f(t_j)\ra+A(s_i)+A(t_j),\qquad
 A(t)=\tfrac12(\|F(t)\|^2-\|f(t)\|^2).
\]
The determinant of order $d+3$ vanishes. By the analytic product
argument above it vanishes on the rectangle of all samples, hence
on the connected open region $\max_i s_i<\min_j t_j$ by analytic
continuation. This proves the rank bound. No stationarity is used.
\end{proof}

In probabilistic terms, for a mean-square continuous centered process
take $F(t)=X_t$ in $L^2$. A dimension $D$ in \eqref{ct-sum} gives a
process $Y_t=\sum_{j=1}^D f_j(t)Z_j$ with independent standard Gaussian
coefficients, the original variances, and all original covariances across
the cuts. Its incremental variances are nowhere larger. Thus finite
separated rank gives a uniform finite-rank replacement preserving
arbitrarily large fractions of all pairs. For analytic kernels of
infinite separated rank even a positive fraction of preserved
incremental variances is impossible under nonatomic independent
sampling in any finite rank.

\subsection*{Vanishing errors without a contraction hypothesis}

The rank obstruction in fact works when all uncounted distances
are unrestricted, and even the counted distances can have small errors.
For probability laws $\rho_n$ on $I$ converging weakly to a nonatomic
law, let $S_n,T_n$ be independent with law $\rho_n$. For any Borel
maps $f_n:I\to\R^d$ and any $\eta_n\downarrow0$ put
\[
 \pi_n=\Pr\left(
 \left|\|f_n(S_n)-f_n(T_n)\|^2-\|F(S_n)-F(T_n)\|^2\right|\le\eta_n
 \right).
\]
This includes arbitrary assignments on finite meshes. There is no
bound on the size, oscillation or expansion of the maps.

\begin{theorem}[Approximate distance preservation]\label{ct-robust}
For the analytic kernels in Theorem~\ref{ct-general},
$\limsup_n\pi_n>0$ implies $p\le d+2$.
For the analytic stationary distances in Theorem~\ref{ct-analytic}
it forces \eqref{ct-spectrum}. In every case where
Theorem~\ref{ct-law} specifies a sharp fraction in dimension $d$,
the supremum of $\pi_n$ over arbitrary maps tends to that same
fraction. This conclusion holds also for Theorem~\ref{ct-density}.
\end{theorem}
\begin{proof}
We give the sampling step in detail since the images of nearby
times need have no limit. If $\limsup\pi_n>1-1/k$, put $q=k+1$.
For every fixed $L$ there is positive probability under the limiting
law that $q$ ordered separated groups of $L$ independent times each
admit points in $\R^d$ realizing all the cross distances.

Indeed along a subsequence the expected edge fraction among a fixed
large number $M$ of independent samples exceeds $1-1/k$ by a fixed
amount, joining the indices of successful pairs. By Erd\H os--Stone
and boundedness there is probability bounded below of a complete
$q$-partite graph with $qL$ vertices per part. With probability
tending to one all times are distinct, since the diagonal is closed
and has zero limiting probability. Successively selecting separated
groups as in Theorem~\ref{ct-cost} and using a finite union bound
fixes a choice of the indices with probability bounded below along
a subsequence.

For each fixed tolerance $\eta\in[0,1]$ the set of weakly ordered time
tuples admitting the cross distances up to squared error $\eta$ is
closed. Translate one realizing image to zero. The cross graph is
connected with diameter at most two, so all images lie in a fixed
compact ball, independently of the data and tolerance. Projection
of this compact feasibility set proves closedness. Weak convergence
of product laws now gives the same positive lower bound at every
fixed positive tolerance under the limiting law. Intersecting down
to zero, and discarding coincidences, proves the sampling claim.

For $k=1$ take $L=d+3$ and apply the determinant test of
Theorem~\ref{ct-general}. The determinant vanishes on a positive
product measure subset of the ordered region and hence identically
there, by covering with countably many open rectangles and using
analyticity. For stationary distances use the mixed difference test of
Theorem~\ref{ct-analytic} in the same way. For the sharp upper bounds
use the forbidden separated groups of Theorems~\ref{ct-density}
and~\ref{ct-law}. Their dimension arguments used only the prescribed
cross distances, including for $k=1$. The lower bounds use the
corresponding contractions for the limiting law with fixed quantile
cuts. Cross pairs of distinct intervals converge in probability
mass to the required fraction because the boundaries have zero
limiting mass. The isometric case gives one directly.
\end{proof}

\begin{cor}[A moving error threshold]\label{ct-small}
Let $K_0,K_1$ be continuous Hilbert Gram kernels on $I$, of finite
and infinite separated rank respectively. Assume $K_1$ is analytic
off the diagonal. Write $g_i(s,t)$ for the respective squared distances.
Take $\varepsilon_n>0$ and use targets
$g_0+\varepsilon_n g_1$ in Theorem~\ref{ct-robust}.
If $\eta_n=o(\varepsilon_n)$, every fixed dimension has
$\pi_n\to0$, uniformly over arbitrary assignments.
If $\liminf\eta_n/\varepsilon_n>0$, a positive fraction is attainable
for every $d\ge 2+p_0$, where $p_0$ denotes the separated rank of $K_0$.
In the second assertion it suffices that $K_0$ have such a realization
up to translations, since these preserve its distances.
\end{cor}
\begin{proof}
On a successful separated rectangle the matrix of cross squared distances
of the assigned vectors has rank at most $d+2$. Subtract the matrix
of $g_0$, of rank at most $p_0+2$, and divide by $\varepsilon_n$.
The result approximates the matrix of $g_1$ within $\eta_n/\varepsilon_n$
with rank at most $d+p_0+4$. Adding row and column functions and
scaling gives an approximation to the matrix of $K_1$ with rank at
most $d+p_0+6$ and vanishing error. Apply the sampling proof above
with two groups of $d+p_0+7$ points. Instead of compactness of the
assigned vectors use the distance of the $K_1$ matrix to the closed
set of rank at most $d+p_0+6$. The determinant would vanish on a
positive product measure set, which contradicts infinite separated rank
by analyticity.

Conversely, by uniform continuity choose a small interval of positive
limiting mass with $g_1$ throughout smaller than half the positive
lower limit of the ratios. Split it into two pieces of positive mass.
Use the one-cut contraction for $K_0$ with this separating cut.
Every pair crossing the cut within the small interval succeeds for
large $n$, proving the assertion by weak convergence.
\end{proof}

In particular for targets $|s-t|+\varepsilon_n(1-e^{-(s-t)^2})$
the threshold holds already in dimension two. Use the two-ray
contraction for $|s-t|$ at the chosen cut. The analytic Gaussian
kernel has infinite separated rank since translates on any interval
become exponentials with distinct rates after division by a common
Gaussian factor. Thus even a perturbation tending to zero arbitrarily
fast changes the limiting fraction from at least $1/2$ for the
unperturbed problem to zero at errors of smaller order.

\section{The spectral law on a circle}

Closing time into a loop changes both the rank obstruction and the
dimension of its extremal realizations. Put $\mathbb T=\R/2\pi\Z$,
with normalized Haar measure. Consider a continuous Hilbertian
squared distance $g(t-s)$ on $\mathbb T$, real analytic away from zero.
There are summable symmetric weights $w_n\ge0$ with
\begin{equation}\label{ct-weights}
              g(t)=2\sum_{n\ne0}w_n(1-e^{int}).
\end{equation}
Indeed center a Hilbert realization at its Haar mean. Its Gram
kernel is $\text{constant}-g(t-s)/2$ by averaging squared
distances. The Fourier coefficients of this kernel are squared
norms of vector Fourier coefficients, summable by Parseval.

\begin{theorem}[Positive density on a circle]\label{ct-loop}
The following are equivalent.
\begin{enumerate}
\item Some finite-dimensional contraction preserves a positive
probability of pairs under a nonatomic law.
\item On $0<t<2\pi$, $g$ is an exponential polynomial.
\item Outside finitely many indices, $w_n$ agrees with a rational
function of $n$.
\end{enumerate}
In the affirmative case arbitrarily large fractions below one are
attainable in finite dimensions, uniformly in the choice of nonatomic
law. Otherwise even arbitrary assignments under weak convergence
to a nonatomic law and vanishing tolerance have success probability
tending to zero in each fixed dimension.
\end{theorem}
\begin{proof}
Use two separated small arcs and the mixed determinant argument of
Theorems~\ref{ct-analytic} and~\ref{ct-robust}. It gives the
constant-coefficient differential equation on $0<t<2\pi$ by
analytic continuation. Conversely the kernel of the centered
realization on the interval cut at zero has finite separated rank
for an exponential polynomial. Use Theorem~\ref{ct-general} with
quantile cuts. The contracted endpoints must coincide, so this
also gives a contraction on the circle.

Integrating exponential monomials against $e^{-int}$ gives a
rational function of $n$ outside the resonant indices. Conversely
multiply the Fourier coefficients of the kernel by the polynomial
denominator. The resulting distribution is a linear combination
of derivatives of a delta at zero and a trigonometric polynomial,
since the numerator is polynomial and there are finitely many
exceptions. This gives a constant-coefficient differential equation
on the open arc, proving the equivalence. A distributional solution
there has the asserted form by successive integration of first-order
factors.
\end{proof}

We give a sharp law for a large family including periodic filters
with repeated poles, integrated noise of every order and poles at
nonzero Fourier frequencies. Fix a nonzero strictly proper real
rational function $H$ with all poles in the open left half-plane
or at $i m$, $m\in\Z$. First cancel common factors and remove any pair
consisting of a left pole $p$ and a zero at $-p$ by multiplying
$H(z)$ by $(z-p)/(z+p)$, simultaneously for conjugates. This
retains reality and the modulus on the imaginary axis. Repeat
until no such pair remains. Use the following data for this reduced
function.
\begin{itemize}
\item $r$ is the total pole multiplicity in the open left half-plane.
\item $J$ is the pole order at zero, taken as zero in its absence.
\item $m_1,\ldots,m_s$ are the distinct positive integers with a
pole at $i m_\nu$ of order $j_\nu$.
\end{itemize}
For $n\ne0$ set $w_n=|H(in)|^2$ away from the poles and zero at
the poles. One may also add a positive mass at each of $h$ pairs
of distinct opposite nonzero integer frequencies away from the poles.
Write
\[
          R=r+J+2\sum_{\nu=1}^s(j_\nu+1),\qquad
          b=\ind_{\{J>0\}}+2s .
\]

\begin{theorem}[Sharp periodic dimension]\label{ct-looplaw}
For these weights the least dimension preserving all cross distances
among $q\ge2$ consecutive arcs of any positive lengths is
\begin{equation}\label{ct-loopcost}
                   D_{\mathbb T}(q)=q(R+1)-b+2h .
\end{equation}
A contraction suffices in that dimension. In dimension $d$ the sharp
preserved fraction is $1-1/k$, where $k$ is the largest feasible
$q$, taking $k=1$ when there is none. This holds for every nonatomic
law, in the uniform mesh asymptotic over all sets of distinct times,
and for arbitrary assignments at vanishing tolerance under weak
convergence to a nonatomic law. For a pure spectrum of $h$ pairs
of lines the sharp fraction is one if $d\ge2h$ and zero otherwise.
\end{theorem}

For example the spectrum $w_n=1/n^{2J}$, $J\ge1$, costs
$(J+1)q-1$ dimensions. A Brownian bridge with its endpoints identified
has squared increments proportional to $t(2\pi-t)$ and costs $2q-1$,
one dimension more than Brownian motion on a line. For the circular Mat\'ern models and the
related Markov property see Huang and Li \cite{HL} and Bolin,
Simas and Wallin \cite{BSW}. Here the family
$w_n=(\lambda^2+n^2)^{-r}$ with $\lambda>0$ and positive integral
$r$ costs $(r+1)q$.

\begin{proof}
Here is the Fourier calculation used on both sides of the proof.
For a pole $\alpha$ in the frequency variable of order $l$, the
sum with coefficients $(n-\alpha)^{-l}$, omitting $n=\alpha$ if
necessary, is on the open arc
\[
   e^{i\alpha t}P(t),\qquad
   \deg P=\begin{cases}l-1&\alpha\notin\Z,\\ l&\alpha\in\Z.\end{cases}
\]
Indeed applying $(d/dt-i\alpha)^l$ gives $i^l$ times the periodic
delta of mass one in Haar normalization, less $i^l e^{i\alpha t}$
if $\alpha$ is integral. In the latter case the leading coefficient
is $-i^l/l!$. In the former case a smaller degree would make
$(d/dt-i\alpha)^{l-1}$ of the series supported at zero, whereas
its Fourier coefficients are a nonzero constant times
$(n-\alpha)^{-1}$, not polynomial. Here one may also compute the
first-order sum directly as a nonzero multiple of $e^{i\alpha t}$
on this arc by integrating its Fourier coefficients.
When several poles are omitted, changing values at the other
omitted indices adds just the corresponding harmonics.

For the upper bound let $u$ have Fourier coefficients $H(in)$,
zero at poles, including the constant coefficient $H(0)$ when
defined. It is real and square integrable. Rotate a cut to zero
and realize the filter part by $F(t)(x)=u(t-x)-u(-x)$.
On each arc not containing $t$ this is a combination in $x$ of
the following $R$ real modes:
\begin{enumerate}
\item the $r$ exponential monomials from the left half-plane poles,
reflected in $x$,
\item the powers of degrees zero through $J-1$ when $J>0$, since
the highest power cancels in the difference,
\item the sine and cosine at $m_\nu$ multiplied by powers of degrees
zero through $j_\nu$.
\end{enumerate}
Project onto the sum of these spaces restricted separately to
the $q$ arcs. Its dimension is at most $qR$. Every projected
vector is orthogonal to the $b$ global pole modes (the constant
if $J>0$ and the resonant sines and cosines), since the original
vector is and those modes belong to the projection space.
Each residual is supported on its own arc, and cut residuals
vanish. Compress to $q$ private rays. The $h$ added pairs of lines
give $2h$ circle coordinates as before, proving the upper bound.

For necessity write $K(t)=\sum_{n\ne0}w_n e^{int}$. The scalar
rational function $H(i\xi)H(-i\xi)$ has nonintegral poles at
the two reflected families of total multiplicity $r$ each, since
zeros at reflected poles have already been removed. Its poles at integers $m$ of order $2j$ have
leading Laurent coefficient strictly positive, say $A_m$, since
the product is a squared modulus on the real axis. Thus the
exponential polynomial $K(t)$ on the open arc has a pair of
opposite real-part signs for each nonintegral pole pair, and the
term with frequency $m$ has leading part
\[
           \frac{(-1)^{j+1} A_m}{(2j)!}\,t^{2j}e^{imt}.
\]
This includes the zero frequency if $J>0$.

Place $q$ sufficiently large separated groups of times on the
circle and cut the circle in a gap. In each group take the following
list of functions, in addition to the constant:
\begin{itemize}
\item all $2r$ growing and decaying functions,
\item $t,\ldots,t^{2J-1}$ if $J>0$,
\item sines and cosines at $m_\nu$ times powers through degree
$2j_\nu$, and the $2h$ added harmonics.
\end{itemize}
Every function is forced into the coordinate span modulo constants
by a single external group. Indeed the kernel $K(t-s)$ for $s<t$
has an invertible mixed coefficient matrix on the list, by
antitriangularity on each pair of opposite exponents. For frequency
zero deleting the constant row and column leaves the indicated
powers through $2J-1$. The same holds in the reverse order by
transposition. The analytic zero bound of Theorem~\ref{ct-law}
again permits coefficient extraction from any sufficiently many
distinct points.

Each group needs at least one more dimension, by the same
continuation of a squared-distance identity. Growing modes give
the earlier exponential contradiction. For only polynomial and
oscillatory terms let $j_*$ be the largest of $J,j_1,\ldots,j_s$.
The greatest forced polynomial degree exceeds $j_*$ unless the
only pole is simple at zero. Squaring the leading vector then
exceeds the degree $2j_*$ of the continued squared distance,
by the positive mean square of a nonzero trigonometric sum.
For a simple pole at zero alone the continued squared distance
has negative leading quadratic coefficient. Thus the additional
dimension is necessary in every case.

As in the proof of Theorem~\ref{ct-law}, let $W_i$ be the vectors
from combinations of evaluations annihilating the whole list and
the constant. Enlarge $W_i$ by coefficient vectors for the growing
modes, the powers of degrees $>J$ at zero, and powers of degrees
$>j_\nu$ at the resonant frequencies. Call the result $U_i$.
These spaces are mutually orthogonal, since no two selected
modes can pair across groups, and
\[
                \dim U_i\ge 1+r+(J-1)_++2\sum_\nu j_\nu
                         =1+R-b.
\]
The middle powers of degrees $J$ and $j_\nu$, with their
respective frequencies, give $b$ columns in each group.
After projecting off all $U_i$ and scaling these columns by
fixed positive factors, denote the matrix by $V_i$. Do the same
for the pure additional harmonics and write $T_i$ for their
matrix. For $i\ne l$ the pairings are
\[
          V_i^T V_l=-I_b,\qquad V_i^T T_l=0,\qquad
          T_i^T T_l=I_{2h}.
\]
Indeed the projections change each column by a vector of its own
$U_i$ only. The sign in the first product follows from the leading
term above, since $s^jt^j$ in $(t-s)^{2j}$ has sign $(-1)^j$.
The sine and cosine columns have equal coefficients by the cosine
difference formula.

The Gram matrix of the $V_i$ is an invertible block diagonal
matrix with blocks $I_b+V_i^TV_i$, minus the matrix with every
block $I_b$. Its nullity $u$ is at most $b$, and every projection
of its kernel onto a single block is injective by the block
equations. Consequently $T_i$ pairs with the linear span of all
$V_l$ in rank at most $b-u$, since it pairs only with its own
block and annihilates the projected dependencies. Projecting off
that linear span thus changes the cross product of two harmonic
blocks by a matrix of rank at most $b-u$. The total dimension
outside the $U_i$ is at least
\[
               qb-u+2h-(b-u)=(q-1)b+2h .
\]
Adding the costs gives \eqref{ct-loopcost}. For pure lines the
mixed rank alone gives the lower bound, and circles attain it.
The density and error assertions now follow from the same
multipartite argument and quantile cuts as on the line.
\end{proof}

\section{Real trees and the number of leaves}

On a compact real tree $T$ write $\ell(x,y)$ for geodesic distance.
Thus every two points are joined by a unique simple arc, isometric to
an interval. Use $\ell$ as a \emph{squared} distance. To see the Hilbert
realization first take a finite subtree rooted at a vertex $o$. For
each $x$ use the indicator of $[o,x]$ in the space of square integrable
functions of length. Its squared distances are $\ell$. These finite
realizations suffice also for arbitrary $T$, since the kernel
$(\ell(o,x)+\ell(o,y)-\ell(x,y))/2$ is positive semidefinite on
every finite set. In this realization any finite set of distinct
points is affinely independent. Indeed a terminal arc of their span
isolates the coefficient of its leaf in any affine relation, and
one continues by deletion. This is the strict negative type of
finite metric trees, cf.\ \cite{DW}.

Write $L$ for the number of leaves, taking $L=\infty$ for infinitely
many. A leaf has connected complement. A branch point has at least
three components in its complement. Assume $T$ has more than one
point and let $\rho$ be a probability giving zero mass to every
metric sphere, including singletons. For a finite tree this is just
the nonatomic hypothesis since spheres are finite. A compact real
tree with finitely many leaves is a finite tree, since every point
lies on an arc between two leaves: extend in different available
directions to maximal distance by compactness.

\begin{theorem}[Contact density on trees]\label{ct-tree}
For $d\ge1$ let
\[
              k=\min\{d,\lfloor(d+L)/2\rfloor\}.
\]
The fraction of pairs realizing $\|f(x)-f(y)\|^2=\ell(x,y)$ in
$\R^d$ is at most $1-1/k$. The same upper bound holds in the limit
under the arbitrary assignments, weak convergence and vanishing
tolerances of Theorem~\ref{ct-robust}. It is best possible for every
$d,L$, even for contractions of $\sqrt\ell$ with a full-support law.

Suppose $\rho$ has full support and $k\ge2$. The bound is attained
by a contraction if and only if there is a set $C$ of $p$ nonleaf
points, $1\le p\le d-k+1$, such that the components of $T\setminus C$
can be grouped into $k$ classes of mass $1/k$ each. All maximizing
contractions are obtained by keeping the projection onto the
affine span of the cuts in the Hilbert realization and replacing
the residuals by vectors of unchanged length in mutually orthogonal
spaces for the different classes, orthogonal also to the cut span.
Each class takes a single ray except that one class may use a plane
if $d\ge p+k$. In that plane the unit directions for any two points
in the class must have inner product at least that of the corresponding
unit Hilbert residuals. These choices are sufficient.

Two cases have simpler descriptions.
\begin{enumerate}
\item When $k=d$, equality holds precisely for the following paths.
Delete one point $c$ and group the components into $d$ classes of
mass $1/d$. In class $i$ take $f(x)-f(c)=\sqrt{\ell(c,x)}e_i$
for an orthonormal basis $(e_i)$.
\item When $d=2k-L$ and $k\ge L$, equality is possible precisely
when one can remove $k-L+1$ nonleaf points, including every branch
point, to leave $k$ components of mass $1/k$. The cuts and the
maximizer are then unique up to isometry of the images. Terminal
pieces are square-root rays and the others semicircles.
\end{enumerate}
\end{theorem}

\begin{proof}
We give the dimension obstruction first. A positive probability
of $q$ independent samples forming a complete contact graph would
give $q$ groups of arbitrarily many points in complete cross contact,
by duplication. One may prescribe small disjoint open balls for
the groups before duplication, using a countable base and taking
the balls with disjoint closures. The distance between different
balls separates into a function of each variable plus a constant.
Indeed the path between two such points passes through the two
fixed boundary points on the arc joining the centers. The functions
vary on samples almost surely by the hypothesis on spheres.
Consequently the spans of the differences within groups are mutually
orthogonal by polarization, and all have dimension at least one.
Thus $q\le d$.

For finite $L$ take the balls in open edges, which have full measure.
Among their centers at most $L$ are terminal in their spanning
subtree. Indeed each terminal center extends outward along a
different branch to a distinct leaf of $T$. Every other group sees
two external groups in opposite directions. Subtracting the squared
distances to a point in each of them recovers the arc parameter by
an affine functional of $f$. If the group were collinear its values
would therefore be affine in the parameter with nonzero slope.
The squared distance to one external point could not be affine at
three distinct parameters. Thus at least $q-L$ groups cost two
dimensions, proving $2q-L\le d$.

A contact fraction larger than $1-1/k$ would give a positive probability
of a $(k+1)$-clique by the ordinary Tur\'an bound, or by sampling
and the multipartite argument above. For the assertion with errors,
the sampling argument of Theorem~\ref{ct-robust} before ordering gives
positive probability for $k+1$ groups of three points in complete
cross contact, with limiting probability law $\rho$, if that bound
is exceeded. To ensure that the groups are localized, use the
following refinement. A sufficiently large fixed sample already
contains a $(k+1)$-clique with probability bounded below. With only
an arbitrarily small loss ensure its points are separated by a
fixed positive amount and, for finite $L$, avoid fixed neighborhoods
of all vertices. These statements follow by weak convergence
and the absence of atoms. A finite cover and passage to a subsequence
select disjoint balls of the indicated kind with positive lower
probability for a successful clique. Duplicate while retaining
membership of each new sample in the corresponding ball. Pass
to the limit for all the cross distances as in
Theorem~\ref{ct-robust}, allowing closed balls still separated and
still inside open edges when required. This gives the same
dimension contradictions.

We describe the equality argument for contractions, including the
partition step used for paths below. Let $W$ be the indicator of
contact off the diagonal. For a maximizing fraction $1-1/k$,
vary the law to $(1+\delta h)\rho$ for any bounded mean-zero $h$.
The sphere hypothesis is retained, so both signs of $\delta$
show that $\int W(x,y)\,d\rho(y)=1-1/k$ almost everywhere.
There is positive probability of a $k$-clique, since $j<k$ typical
points have a common neighborhood of measure at least $1-j/k$.
For a typical such clique the complements of its neighborhoods
each have mass $1/k$ and cover almost everywhere by exclusion of
a larger clique. They thus partition modulo null sets. Within a
part, an edge together with the other $k-1$ clique vertices would
give a larger clique. Fubini shows these edges have measure zero.
The degree identity gives almost all cross edges.

Take closed supports of the restricted laws. These cover $T$ and
different supports have all cross contacts by continuity. Intersections
are universal points, those preserving their distance to every
point. There are at most $d+1$ universal points by affine independence.
Let $C$ be the set of universal nonleaves and put $p=|C|$.
Every component of $T\setminus C$ has a single label, apart from
possible ambiguity at universal leaves. Indeed an arc between
two nonuniversal points cannot encounter a leaf in its interior.
Away from universal points the label is locally constant.
All $k$ labels occur, so $p\ge1$.

Translate at one cut and project onto the span of the cut values,
of dimension $p-1$. Distances to cuts force the same projections
and residual lengths as in the Hilbert realization. The residual
is nonzero at each noncut by affine independence. For points in
different components, the arc between them contains a cut $c$.
In the Hilbert realization based at $c$ the directions of different
branches at $c$ have orthogonal spans and the cut span splits
accordingly. Hence the Hilbert residuals in different components
are orthogonal. The residuals of $f$ for different labels must
therefore be orthogonal as well, since those pairs are contacts.
It follows that
\[
                            d\ge p-1+k.
\]

For finite $L$ there are
$1+\sum_{c\in C}(\deg c-1)\le p+L-1$ components, since the sum
of $\deg c-2$ over all branch points is $L-2$ by the tree degree
formula. Thus the spare dimension $d-(p-1+k)$ is at most one,
being zero if $k=d$ and at most $d-2k+L$ otherwise.
A one-dimensional class must use a single ray. Within one component
the residual is continuous and nonzero, and between components
opposite signs violate contraction since the Hilbert residuals
are orthogonal. In a plane the inner product test is precisely
the contraction inequality after canceling the common projections.
Conversely for any indicated grouping and choices, keep the cut
projections and replace the residuals as stated. The result is a
contraction preserving all cross-class distances, hence attains
the bound. In particular fixed rays always suffice for existence.

When $d=k$ we have a single cut, with one direction per label,
proving the first description. At $d=2k-L$ both the component
and dimension inequalities must be equalities. Every
branch point is a cut and each label occurs once. The cut points
in the open edges are forced: on rooting at a leaf, the mass
strictly beyond each cut is a multiple of $1/k$. Along any open
edge that mass decreases strictly and continuously by full support
and absence of atoms. Between adjacent cuts or between a cut and
an endpoint the entire piece has mass $1/k$, so all interior
multiples are used. This proves uniqueness. Projection onto the
cut span traverses each connecting chord linearly, as follows by
intersecting the root arcs in the Hilbert model. A segment of
length $b$ between two cuts has residual length $\sqrt{t(b-t)/b}$,
and a terminal piece has residual length $\sqrt{t}$ from its cut.
The one-dimensional residual spaces and continuity force one ray
per piece, giving the asserted shapes. Conversely compress each
Hilbert residual to its length on a separate ray. This realizes
every cross pair and decreases the remaining distances weakly.

For sharpness when $k=d$ use a star with $L$ branches grouped into
$d$ classes and an atomless positive length density of the indicated
masses. For infinitely many branches take lengths tending to zero
and positive summable masses in each class. When $k>L$, split the
star into $k$ pieces by inserting $k-L$ additional cuts, assign
each piece mass $1/k$, and use the preceding construction in
$2k-L$ dimensions. The case $k=1$ is immediate.
\end{proof}

\section{Prescribing the equality relation}

We turn to $g(x)=x$. For an $m\times n$ array $A$ of symbols $0,+$ let $\mr(A)$ denote the least ordinary rank of a real matrix with zeros and strictly positive entries in the indicated places. Let $\widehat A$ append a row and a column of plus signs, including their corner. In particular
\[
      \mr(\widehat A)=\mr(A)\quad
      \text{if $A$ has no zero row or zero column},
\]
by adjoining sums of rows and columns.

Let $m,n\ge1$ and fix a clock independent of the magnitudes in any realizing matrix. Put
\[
 \begin{gathered}
   N=m+n+2,\qquad M=10^6N^6,\qquad
   h_L=(m+1)/M,\qquad h_R=(n+1)/M,\\
   \tau_i=i/M\ (1\le i\le m),\qquad
   \sigma_j=j/M\ (1\le j\le n),\qquad T=1+h_R.
 \end{gathered}
\]
Use either the full interval $[0,T]$ or its equally spaced mesh of step $1/M$. Let $\mathcal C(A)$ consist of the pairs below, requiring strict inequality on every other pair.
\begin{align*}
     &\{t,1\}            &&(0\le t<1),\\
     &\{0,1+s\}          &&(0<s\le h_R),\\
     &\{\tau_i,1+\sigma_j\} &&(A_{ij}=0).
\end{align*}
Variables here range over the chosen domain. The change $u=t/T$, $f_{\rm unit}(u)=f(Tu)/\sqrt T$ transfers the statement to $[0,1]$.

\begin{theorem}[Two stars and a sign pattern]\label{ct-rank}
The least dimension of a half-H\"older path with full contact relation $\mathcal C(A)$ equals $\mr(\widehat A)$, on either domain. The paths may all be based at zero. Each based path in this stratum is exposed in the based unit ball.
\end{theorem}

\begin{proof}[Necessity and exposure]
Translate $f$ to $f(0)=0$. Set
\[
              e=f(1),\quad P(t)=f(t),\quad Q(s)=f(1+s)-e
                   \qquad(0\le t\le1,\ 0\le s\le h_R).
\]
The two stars say
\begin{equation}\label{ct-stars}
  \|e\|=1,\quad 2\la e,P(t)\ra=t+\|P(t)\|^2,\qquad
                2\la e,Q(s)\ra=s-\|Q(s)\|^2.
\end{equation}
Both scalar products are strictly positive for positive arguments, the latter by strict inequality between times $1$ and $1+s$. The squared defect across the two sides is
\begin{equation}\label{ct-defect}
        1+s-t-\|e+Q(s)-P(t)\|^2=2\la P(t),Q(s)\ra .
\end{equation}
The matrix of pairings of the $P(\tau_i)$ and $Q(\sigma_j)$, with $e$ appended on each side, has pattern $\widehat A$ and rank at most $d$.

Take a countable dense selection of the two stars, including the edge $\{0,1\}$, or all star edges on a mesh. On each selected edge $u<v$ test a competing path $p$ by the functional
\[
                \left\langle \frac{f(v)-f(u)}{\sqrt{v-u}},
                                      p(v)-p(u)\right\rangle .
\]
Sum with strictly positive summable weights. This is continuous even for the uniform norm. Maximization forces agreement with $f$ on each selected increment by Euclidean strict convexity. Since those edges connect a dense set to zero, there is just one maximizer.
\end{proof}

A bounded normalization will allow us to prescribe the clock before choosing any real matrix.

\begin{lemma}[Affine normalization]\label{ct-normal}
If a nonnegative matrix with $p$ columns, without zero rows or columns, has rank $D$, its pattern is realized by
\[
                1+\la u_i,v_j\ra,\qquad
       u_i,v_j\in\R^{D-1},\qquad \|u_i\|\le p,\quad \|v_j\|\le1 .
\]
For a rational matrix the vectors can be chosen in an extension of $\mathbb Q$ generated by square roots of positive rationals.
\end{lemma}
\begin{proof}
Normalize columns to sum one. Their affine span has dimension $D-1$, since it lies in the sum-one hyperplane and the linear span has dimension $D$. Use affine coordinates $v_j$ with mean zero and $\sum_j v_jv_j^\top=I$ on that span, obtained by centering and whitening the scatter matrix. For rational input one may use a rational basis and a triangular factorization of the positive definite scatter matrix with rational unit triangular factor and positive rational diagonal. Only the diagonal normalization requires square roots. The $i$th entry of a column is an affine function with positive constant term equal to its row mean. Divide by this mean to obtain $1+\la u_i,v_j\ra$. The sum of their squares over $j$ is $p+\|u_i\|^2$ and is at most the square of their sum, $p^2$, by nonnegativity. Also $v_jv_j^\top\le I$.
\end{proof}

\begin{proof}[Sufficiency in Theorem~\ref{ct-rank}]
Apply Lemma~\ref{ct-normal} to a realizing matrix for $\widehat A$, then discard the border. Put the resulting vectors in $e^\perp$ for a unit vector $e$ in $\R^D$. We construct the whole path and restrict it if needed. Set
\[
 U(t)=\sum_i(1-2M|t-\tau_i|)_+u_i,\qquad
 V(s)=\sum_j(1-2M|s-\sigma_j|)_+v_j .
\]
At most one coefficient on either side is positive. Define
\begin{equation}\label{ct-formula}
\begin{split}
  P(t)&=a(t)(e+U(t)),\qquad
       a(t)=\frac{t}{1+\sqrt{1-t(1+\|U(t)\|^2)}},\\
  Q(s)&=b(s)(e+V(s)),\qquad
       b(s)=\frac{s}{1+\sqrt{1+s(1+\|V(s)\|^2)}} .
\end{split}
\end{equation}
These formulas solve \eqref{ct-stars} with $P(0)=Q(0)=0$ and $P(1)=e$. For $t,s>0$ the defect in \eqref{ct-defect} has sign given by $1+\la U(t),V(s)\ra$. This is a convex combination of $1$ and $1+\la u_i,v_j\ra$ when both vectors are active, and is $1$ otherwise. It vanishes precisely on the prescribed additional pairs.

We check all other strict inequalities. On the two short intervals $[0,h_L]$ and $[0,h_R]$ write $x$ for the argument and $Z$ for $U$ or $V$. Outside finitely many corners,
\[
 \|Z\|\le N,\quad \|Z'\|\le2MN,\quad
 w=1+\|Z\|^2\le2N^2,\quad xw\le2N^3/M,\quad |(xw)'|\le6N^3.
\]
In particular the radicals are defined. Each scalar coefficient in \eqref{ct-formula} is at most $x$, with derivative in absolute value at most $1+6N^4/M\le2$. Each vector function is therefore $6N^2$-Lipschitz on its short interval. The square of this Lipschitz constant times $N/M$ is less than one, giving strict half-H\"older inequality there.

For $h_L\le x\le1$, $P(x)=a_0(x)e$ with $a_0(x)=1-\sqrt{1-x}$. The strict inequality between two such points below $1$ follows by squaring a difference of positive square roots. For $t<h_L<x<1$, the defect of $\{t,x\}$ is
\[
    1-t-(1-x)-\|P(x)-P(t)\|^2
             =2\sqrt{1-x}\,(a_0(x)-a(t)).
\]
If $U(t)=0$ this is positive. Otherwise $t\le h_L-1/(2M)$ and rationalizing the difference of the radicals gives
\[
  0\le a(t)-a_0(t)\le2t^2N^2\le2N^4/M^2
        <1/(4M)\le a_0(h_L)-a_0(t).
\]
This verifies every pair and completes the proof.
\end{proof}

\section{Realization spaces inside the ball}

We give the geometric transfer in all dimensions. A candidate $l$-polytope face lattice $\mathcal L$ is a finite graded lattice with bottom of dimension $-1$, top of dimension $l$, each element the join of its vertices and the meet of its containing facets, and two intermediate elements in each interval of rank difference two. These necessary conditions can be checked in polynomial time. We use $l\ge2$. Take rows indexed by facets and columns indexed by vertices, and set $A_{ij}=0$ precisely for incidence. No row or column is all zero.

Choose a full flag, and for each face in it starting with its vertex choose a vertex in that face outside the preceding one. These $l+1$ vertices form an affine basis in every realization. The space $\mathcal R(\mathcal L)$ consists of labelled realizations with this basis fixed at $0$ and the standard basis vectors of $\R^l$. This convention removes affine transformations, including reflections. Write $\mathcal X(\mathcal L)$ for the based stratum prescribed by $\mathcal C(A)$ in $\R^{l+1}$.

\begin{theorem}[Retraction and local structure]\label{ct-retract}
On both domains there are continuous maps
\[
  \mathcal R(\mathcal L)\ \xrightarrow{\ S\ }\ \mathcal X(\mathcal L)\
                    \xrightarrow{\ B\ }\ \mathcal R(\mathcal L),
                  \qquad B S=\mathrm{id}.
\]
On the interval the maps are continuous for either topology in Theorem~\ref{ct-univ}. The map $B$ uses only rational operations on the values at the marked times, also after rescaling to $[0,1]$. On the mesh the stratum is locally a product of the realization space with open Euclidean parameters, with $B$ the projection, at every point of the stratum.
\end{theorem}

\begin{proof}
From any path recover
\begin{equation}\label{ct-frame}
      u_i=\frac{P(\tau_i)}{\la e,P(\tau_i)\ra}-e,\qquad
      v_j=\frac{Q(\sigma_j)}{\la e,Q(\sigma_j)\ra}-e
                         \qquad\text{in } e^\perp .
\end{equation}
By \eqref{ct-defect}, $1+\la u_i,v_j\ra$ has the required pattern. Thus the convex hull of the $v_j$ has the prescribed supporting faces. We spell out the combinatorial point that this produces precisely the given lattice.

Every nonempty declared face is represented by the convex hull of its indicated points, by intersecting the supporting faces of its containing facets. A point with an outside label does not lie in that intersection by the meet condition. Thus different labels of vertices give different points, each exposed, and increasing chains are strict. Full flags force the hull to have dimension $l$ and each declared face to have its assigned dimension. To exclude further faces, argue by increasing dimension. A declared edge has precisely its two declared vertices. In a declared face of dimension at least two, all ridges of any declared facet of that face are already declared by induction. Each such ridge belongs to two declared facets by the interval condition, so no edge of the facet adjacency graph leads from a declared facet to an undeclared one. That graph is connected, by polarity and connectedness of the edge graph of a polytope. The latter follows by climbing a generic linear functional along edges to its unique maximum. Hence every facet is declared, proving the assertion.

Express the $v_j$ in the specified affine frame to define $B$. Solving for the coefficients by the Gram matrix of the frame differences is rational. For a path on the unit interval put $e'=f_{\rm unit}(1/T)$ and $Q'_j=f_{\rm unit}((1+\sigma_j)/T)-e'$. The vectors
\[
             \frac{\|e'\|^2 Q'_j}{\la e',Q'_j\ra}-e'
\]
are the $v_j$ multiplied by the same positive factor, leaving all frame coordinates unchanged. This proves the field assertion about $B$.

For $S$, take the framed realization, center at the mean of its vertices and whiten their scatter by the positive definite inverse square root. Fix $e$ once and identify $e^\perp$ with $\R^l$. Write $v_j$ for the transformed vertices. Each supporting affine functional, positive inside, now admits a unique scaling to $1+\la u_i,\cdot\ra$ since the origin is interior. The normal depends continuously on the points, by solving on an affine basis of the facet. The proof of Lemma~\ref{ct-normal} gives the same norm bounds using the $n$ vertices. Apply \eqref{ct-formula}. The resulting path recovers the chosen $v_j$ in \eqref{ct-frame}, so $B S=\mathrm{id}$. The construction is continuous even in the half-H\"older norm. On each short interval its pieces have fixed breakpoints and derivatives depending uniformly continuously on the parameters in a small compact neighborhood, since the radicals stay positive. The part between $h_L$ and $1$ is independent of the realization, so differences of nearby paths have Lipschitz constant tending to zero on the entire interval.

Finally consider the mesh. Choose a local orthonormal frame on $e^\perp$ near the given $e$. In addition to the framed realization use three types of parameters.
\begin{enumerate}
\item the direction $e$,
\item an arbitrary invertible affine frame placing the $v_j$ in $e^\perp$,
\item the vectors obtained as in \eqref{ct-frame} at every other interior left time and every unmarked positive right time.
\end{enumerate}
The $u_i$ are determined by their supporting hyperplanes with the indicated normalization, valid on the open set where zero lies strictly inside. At each interior left time the strict bound $\|P(t)\|^2<t$ gives $\la e,P(t)\ra<t$ by \eqref{ct-stars}. Thus the smaller root in \eqref{ct-formula} is forced and its discriminant is positive. The positive right root is forced as well. All remaining conditions are strict inequalities in the parameters, finitely many on the mesh. Conversely these parameters reconstruct the path by continuous formulas, with continuous inverse given above. This proves the local product assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ct-univ}]
We recall the form of the universality theorem of Richter-Gebert used here \cite{RG}. Given a primary semialgebraic set over the integers, specified by polynomial equalities and strict inequalities, a candidate face lattice in dimension four can be constructed in polynomial time with framed realization space stably equivalent to the given set. In particular four-polytope realizability is complete for the existential theory of the reals, and every nonempty finite simplicial complex occurs up to homotopy as such a realization space. The framing by a flag gives the same model as quotienting by affine transformations, via the unique affine change of frame.

The incidence pattern and our equally spaced mesh have polynomial size. Theorem~\ref{ct-retract} gives equivalence of nonemptiness. Inputs failing the elementary lattice checks may simply be sent to an infeasible instance, for example the diagonal plus pattern of size six with zeros elsewhere. Membership in $\etr$ on either domain follows from Theorem~\ref{ct-rank} by asking for a real factorization through dimension five with the indicated zeros and positive entries. This proves the first assertion, with exposure from that theorem. The second follows by the retraction $S B$.

For the third use the singleton $\{\xi\}$, described by a polynomial and a rational isolating interval. We recall why the arithmetic version of stable equivalence applies even if the path includes transcendental coordinates. Rational equivalences over $\mathbb Q$ preserve points over every subfield $F$ of $\R$ in both directions. In a stable projection a nonempty fiber above an $F$-point is described by linear equations and strict linear inequalities with coefficients in $F$. Elimination over $F$ followed by density in the free coordinates gives an $F$-point of the fiber. Thus a realization over $F$ implies $\xi\in F$. Take the field generated by the specified path coordinates and apply the rational map $B$.
\end{proof}

\begin{cor}[An arithmetic threshold for the two stars]\label{ct-field}
For the relations $\mathcal C(A)$, dimension five is the first dimension in which one can force $\sqrt[3]2$ into the coordinate field on a mesh. In dimension at most four, every nonempty such stratum has a representative with all mesh coordinates in a finite multiquadratic extension of $\mathbb Q$.
\end{cor}
\begin{proof}
Fang et al.\ \cite[Section~2, in particular Theorem~2.6]{Fang} proved that every nonnegative sign pattern of minimum rank at most four attains its minimum over the rationals. Apply this to $\widehat A$. In the rational version of Lemma~\ref{ct-normal}, choose the whitening by triangular elimination. Each coordinate of $v_j$ is rational times a square root of a positive rational depending only on the coordinate index. The dual change for the $u_i$ uses the reciprocal square roots. Thus the squared norms are rational. At the mesh points $U,V$ in \eqref{ct-formula} are individual vectors or zero, so the radicals add only square roots of rationals, as does the rescaling to $[0,1]$. A finite multiquadratic field has degree a power of two and cannot contain $\sqrt[3]2$. Theorem~\ref{ct-univ} gives the other direction.
\end{proof}

\section{Global realization spaces with ordered marked times}

The fixed-clock retraction leaves a natural question about the topology
of the entire stratum. We now let the marked times move in their
prescribed order. This replaces a local product by a global product.
First we give an interpolation principle that also works with all
marked times fixed.

For a pattern $A$ retain just the marked mesh
\[
 0< t_1<\cdots<t_m<1<1+s_1<\cdots<1+s_n
\]
together with zero. The two stars use the centers $1,0$ as before,
and the additional pairs are specified by $A$. On the interval
$[0,1+s_n]$ the stars cover every time. Paths are based at zero.
If clocks vary we include the marked times in the data and use
the uniform topology after linear reparametrization to $[0,1]$.
Equivalently one may also divide the values by $\sqrt{1+s_n}$
to keep the unit bound on $[0,1]$.

\begin{theorem}[Forgetting the unmarked times]\label{ct-path}
For any pattern and dimension, restriction from the interval to the
marked mesh is an orthogonally equivariant homotopy equivalence.
It admits a continuous equivariant section and a homotopy to the
section after restriction that fixes the marked values and times.
This holds both for fixed marks and for moving ordered marks.
\end{theorem}
\begin{proof}
For the left and right paths $P,Q$ the clocks are recovered from
the vectors by
\[
    t=2\la e,P\ra-\|P\|^2,\qquad s=2\la e,Q\ra+\|Q\|^2 .
\]
The strict same-side conditions on two ordered points $X,Y$ become
\begin{equation}\label{ct-side}
 H_L(X,Y)=\la e-Y,Y-X\ra>0,\qquad
 H_R(X,Y)=\la e+X,Y-X\ra>0
\end{equation}
on the respective sides, by subtracting these clock values and
the squared distance. On the left omit pairs ending at $e=P(1)$.
On the right include $Q(0)=0$. Every other cross condition is a
sign of $\la P,Q\ra$ by \eqref{ct-defect}.
Both expressions in \eqref{ct-side} are separately concave.
Replacing any portion by a chord preserves strict same-side
conditions. Indeed for comparisons with points outside the chord
use separate concavity. Within a chord $X+\theta(Y-X)$
the test for $\theta<\theta'$ is at least
$(\theta'-\theta)H_\bullet(X,Y)$ by direct substitution.
For a final chord to $e$ on the left the latter lower bound is
zero, but the test itself equals
$(\theta'-\theta)(1-\theta')\|Y-X\|^2$.
These inequalities imply strictly increasing recovered clocks.
In particular a chord can always be parametrized by its recovered time.

Insert an unmarked point at the arithmetic midpoint of each consecutive
pair of marks on each side, including zero and treating the left tail
from $t_m$ to $1$ separately without an inserted point. Straighten
the portions between consecutive resulting nodes. There is a continuous
homotopy doing this one portion at a time. Move a cutting time from
the first endpoint to the second, replacing the initial segment of
the portion up to the moving time by its chord. No new cross equality
is introduced, since each nontrivial chord has at least one endpoint
with strictly positive pairing with every positive point on the
opposite side. This is true at an intermediate cutting time by its
unmarked status, and at completion by the inserted node or $P(1)=e$.
The endpoint zero is allowed as the other endpoint.
Continuity follows from continuity of the chord parametrizations
and their strictly increasing time functions. More explicitly,
uniform convergence of strictly increasing clocks with nondegenerate
limiting range gives uniform convergence of the normalized inverses
by compactness. At a collapsing interval both old values and the
chord lie in a set of diameter tending to zero by the common
half-H\"older bound. The marked values were never moved.

It remains to remove any dependence on the inserted data. For each
inserted vector $W$ between marks $X,Y$ put
$V=(X+Y)/2$. Replace $W$ by $V+\delta e$.
For a sufficiently small common $\delta>0$ the change can be made
by simultaneous linear interpolation of the inserted vectors,
reconstructing all clocks and chords along the way. Here are the
details ensuring the choice is continuous.

For each ordered pair of distinct nodes on one side test all choices
of the old and the proposed vectors at the two nodes, omitting the
final left endpoint as in \eqref{ct-side}. At $\delta=0$ all tests
are strictly positive. Indeed replacing one inserted point by the
midpoint of its neighbors is compatible with every other old node by
separate concavity and the chord test, including its own neighbors.
For two proposed nodes the same holds by chord interpolation on
the marked mesh. For each of the finitely many tests write its value
as $h_0+h_1\delta+h_2\delta^2$. Use a positive $\delta$ at most
the minimum of $1$ and all $h_0/(2+2|h_1|+2|h_2|)$.
Separate concavity proves strictness throughout interpolation.
The mixed old and new cross products are positive at every pair
of positive nodes involving a new point. Indeed the two neighboring
pairings are nonnegative and adding $\delta e$ contributes strictly
by \eqref{ct-stars}. This also works if both points are new.
Bilinearity proves the assertion for the interpolation and all
resulting chords.

Take the indicated minimum itself for this first change. After it
all inserted vectors have the displayed form. Increase $\delta$
continuously to the bound determined by tests on proposed and marked
nodes alone. This last choice depends only on marked data and gives
the desired section. All operations commute with orthogonal changes
of coordinates. The argument uses the uniform topology for the
deformation.
\end{proof}

Let $\mathcal Y(\mathcal L)$ denote the stratum on the marked mesh
with moving ordered times for the facet-vertex pattern of an
$l$-polytope as in Theorem~\ref{ct-retract}, in dimension $l+1$.
Let $\mathcal Y_\infty(\mathcal L)$ be its marked interval version.

\begin{theorem}[Global product]\label{ct-product}
Write $m,n$ for the numbers of facets and vertices and
$D=m+n+l+l(l+1)/2$. There is an orthogonally equivariant
semialgebraic homeomorphism
\[
 \mathcal Y(\mathcal L)\ \simeq\
 O(l+1)\times\mathcal R(\mathcal L)\times\R^D ,
\]
with left multiplication on the first factor. The same formula
holds up to equivariant homotopy equivalence for
$\mathcal Y_\infty(\mathcal L)$. Consequently, modulo Euclidean
isometries, the entire realization space in dimension five of such
an ordered contact prescription can have any prescribed nonempty
finite simplicial homotopy type, both on a finite mesh and on a
whole interval. All its individual paths are exposed for their
respective clocks.
\end{theorem}
\begin{proof}
Use the affine data of \eqref{ct-frame}, without any smallness
assumption on the times. Write the marked values as
\[
       P_i=a_i(e+u_i),\qquad Q_j=b_j(e+v_j),\qquad
       u_i,v_j\in e^\perp,\quad a_i,b_j>0 .
\]
The cross conditions are precisely the prescribed signs of
$1+\la u_i,v_j\ra$. Every such configuration comes from a framed
realization $z_1,\ldots,z_n$ and an affine placement of its
vertices $v_j$ with zero strictly interior. Indeed the face lattice
argument of Theorem~\ref{ct-retract} gives the full polytope and all
facets, with zero on their strictly positive sides. The $u_i$ are
then unique. Conversely these placements give all the signs by
normalizing the facet inequalities at zero.

Write the placement as $v_j=J B(z_j-o)$, with $o$ interior,
$B$ symmetric positive definite, and $J$ an isometry of $\R^l$
onto $e^\perp$. These are unique by polar decomposition. The pair
$(e,J)$ gives the orthogonal factor. The space of $B$ is semialgebraically
homeomorphic to $\R^{l(l+1)/2}$ by triangular factorization and
$x\mapsto x-1/x$ on positive diagonal entries. For the varying
interiors use their centroids of vertices $c$ and write
the centered polytope as $\{z:\max_i\phi_i(z)\le1\}$ with linear
$\phi_i$. The map
\[
                 x\longmapsto c+\frac{x}{1+\max_i\phi_i(x)}
\]
trivializes the interiors over the framed realizations, with inverse
obtained by subtracting $c$ and replacing the plus by a minus.
All data in this construction are continuous and semialgebraic,
using the same facet bases as in Theorem~\ref{ct-retract}.

It remains to see that the admissible radial parameters always
contribute a full Euclidean factor, even for badly conditioned
placements. On the left put $w_i=1+\|u_i\|^2$ and
$h_{ij}=1+\la u_i,u_j\ra$. Testing against zero gives $a_i<1/w_i$.
Testing $i<j$ in \eqref{ct-side} gives
\[
       a_i(1-a_j h_{ij})< a_j(1-a_j w_j).
\]
Thus in descending order of $i$ the allowed interval has left
endpoint zero and right endpoint the reciprocal of
\[
        \max\left(\{w_i\}\cup
         \left\{\frac{1-a_jh_{ij}}{a_j(1-a_jw_j)}: j>i\right\}\right).
\]
On the right set $w_i'=1+\|v_i\|^2$, $h_{ij}'=1+\la v_i,v_j\ra$.
Choose $b_n$ freely positive. Then in descending order each $b_i$
has an open interval from zero to the least of the positive roots in
$z$ of
\[
               w_i'z^2+(1-b_jh_{ij}')z-b_j=0,\qquad j>i ,
\]
again by \eqref{ct-side}. Each endpoint function is continuous and
semialgebraic. Normalizing these intervals gives $m+n$ free real
parameters. The recovered clocks increase strictly and the left
times are below one since $a_i<1/w_i$. The cross conditions required
no radial choices. This proves the global product.

The interval assertion follows from Theorem~\ref{ct-path}.
Taking orbit spaces is legitimate for these explicit equivariant
maps and homotopies. Apply \cite{RG} after taking the quotient.
The star functional of Theorem~\ref{ct-rank} proves exposure unchanged.
\end{proof}

\section{Rigidity at the maximum}

We now determine all extremizers for the square-root distance on the interval. Assume a nonatomic probability law with full support on $[0,1]$, put $k=1+\lfloor d/2\rfloor$, and assume $k\ge2$. A \emph{universal time} is in contact with every other time.

\begin{theorem}[Classification of maximizing paths]\label{ct-rigid}
If $d=2k-2$, there is just one maximizing path up to Euclidean isometry. It has the $k-1$ quantile cuts as universal times. The two end pieces are square-root rays and each interior piece is a semicircle, all in mutually orthogonal directions or planes.

If $d=2k-1$, there are two possibilities.
\begin{enumerate}
\item There are $k$ pieces with the same quantile cuts. One piece may use a two-dimensional space of residual directions instead of a single ray, subject only to the within-piece bound \eqref{ct-angle} below.
\item There are $k+1$ pieces. Two of them together have mass $1/k$ and share their residual ray. Each remaining piece has mass $1/k$ and its own residual ray.
\end{enumerate}
Every choice in these descriptions gives a maximizer. The two pieces in the second alternative may be adjacent. The specified cuts are interior universal times. The descriptions may overlap if a planar choice creates an additional universal time. The projection onto the span of increments between successive cuts traverses the intervening chords linearly and is constant beyond the first and last cut. Residuals are measured perpendicular to this span, as specified in the proof.
\end{theorem}

\begin{proof}
Write $\rho$ for the law of a time and $W(s,t)$ for the contact indicator, assigning zero on the diagonal. First, a random tuple of $k+1$ independent times almost surely fails to be a clique. Otherwise we could duplicate each vertex arbitrarily many times, requiring its neighbors to be connected to all copies, with positive probability. Indeed, conditionally on all other vertices the single conditional success probability is replaced by a positive integer power, so positive probability persists. This would give the forbidden multipartite graph from Theorem~\ref{ct-cost}.

For a maximizing path, $D(s)=\int W(s,t)\,d\rho(t)$ equals $1-1/k$ almost everywhere. To see this, replace $\rho$ by $(1+\delta h)\rho$ for any bounded mean-zero $h$. The probability bound of Theorem~\ref{ct-density} applies for both signs of small $\delta$. Its first variation $2\int h D\,d\rho$ must vanish. There is positive probability of a $k$-clique since the common neighborhood of $j<k$ typical points has measure at least $1-j/k$. Choose a typical $k$-clique. The complements of its $k$ neighborhoods, each of measure $1/k$, cover almost everywhere, since a common neighbor would give a larger clique and this extension event has probability zero. They thus partition up to null sets. Within each part there are almost surely no edges, because an edge there together with the other $k-1$ clique vertices would again give a larger clique. These assertions for a typical clique follow by Fubini. The degree identity now gives all cross edges almost surely.

Take the closed supports of the $k$ restricted measures. Their union is $[0,1]$, and any distinct points in different supports are in contact by continuity. Any intersection point of two supports is universal. There are at most $d+1$ universal times, since consecutive increments between any finite collection of them are nonzero and mutually orthogonal by polarization. Thus every open interval left by the universal times belongs to one support only, and all $k$ labels occur on intervals.

List the interior universal times $c_1<\cdots<c_p$, where $p\ge k-1$. Translate to $f(c_1)=0$ and put $H=\operatorname{span}\{f(c_j)\}$. Its dimension is $p-1$. Distances to the universal times determine the orthogonal projection $F$ of $f$ on $H$. It interpolates linearly between the cut values and is constant beyond the first and last. Indeed, subtracting the squared distances to consecutive cuts determines the coefficient of the increment between them as the fraction of that interval traversed, truncated to $[0,1]$. The residual $R=f-F$ has norm
\[
 r(t)=
 \begin{cases}
    \sqrt{(t-a)(b-t)/(b-a)},&a<t<b\text{ between consecutive cuts},\\
    \sqrt{|t-c|},&\text{on an outer piece with nearest cut }c .
 \end{cases}
\]
On different pieces the squared defect is $2\la R(s),R(t)\ra$, by adding distances through the intervening cuts and using orthogonality of the successive projected increments. Consequently residual spans of distinct labels are pairwise orthogonal. Every label needs at least one dimension. This gives
\[
                         d\ge p-1+k .
\]

Write $R(t)=r(t)\omega(t)$ away from cuts, where $\omega$ is a unit vector. Within a single piece the required inequality for $s<t$ is precisely
\begin{equation}\label{ct-angle}
             \la\omega(s),\omega(t)\ra
                  \ge \exp\big(-|\ell(t)-\ell(s)|/2\big),
\end{equation}
where $\ell(t)=\log((t-a)/(b-t))$ between consecutive cuts and $\ell(t)=\log |t-c|$ on an end piece. Indeed the required inner product of residuals is at least $(s-a)(b-t)/(b-a)$ in the former case and $\min(|s-c|,|t-c|)$ in the latter. Thus on a one-dimensional residual space the same unit vector is used throughout a piece, and two pieces of the same label in that space must use the same sign by nonnegativity of their cross product.

In even dimension $p=k-1$ and each label has a single residual ray. The interval masses force the cuts. A linear chord traversed with the displayed residual height traces a semicircle. The increments and all residual directions form an orthogonal frame, giving uniqueness. In odd dimension either $p=k-1$ and there is room for one additional residual direction, or $p=k$ and precisely one label occurs twice, all using rays. The count uses interior cuts only. In the first odd case an endpoint may itself be universal for a suitable planar choice. Conversely place the projected increments orthogonally with lengths $\sqrt{c_{i+1}-c_i}$ and the indicated residual spaces orthogonally to these and each other. The formulas above verify the bound everywhere and equality between distinct labels, so the maximal probability is attained.
\end{proof}


\begin{thebibliography}{99}
\bibitem{MN} F. M\'emoli and T. Needham,
\href{https://arxiv.org/abs/2212.14123}{Comparison results for Gromov--Wasserstein and Gromov--Monge distances}, arXiv:2212.14123 (2022).
\bibitem{VC} C. Vincent-Cuaz, R. Flamary, M. Corneli, T. Vayer and N. Courty,
\href{https://arxiv.org/abs/2110.02753}{Semi-relaxed Gromov--Wasserstein divergence with applications on graphs}, arXiv:2110.02753 (2021).
\bibitem{AC}
F. Andersson and M. Carlsson,
\href{https://doi.org/10.1007/s00020-015-2217-6}{On general domain truncated correlation and convolution operators with finite rank}, Integral Equations Operator Theory \textbf{82} (2015), 339--370.
\bibitem{BCN}
K. Bredies, J. Chirinos Rodriguez and E. Naldi,
\emph{On extreme points and representer theorems for the Lipschitz unit ball on finite metric spaces},
\href{https://arxiv.org/abs/2304.14039}{arXiv:2304.14039}.
\bibitem{BSW}
D. Bolin, A. B. Simas and J. Wallin,
\href{https://arxiv.org/abs/2304.03190}{Markov properties of Gaussian random fields on compact metric graphs},
arXiv:2304.03190.
\bibitem{CGT}
R. Connelly, S. J. Gortler and L. Theran,
\href{https://arxiv.org/abs/2105.01389}{Global rigidity of complete bipartite graphs},
arXiv:2105.01389, Theorem 1.1.
\bibitem{DW}
I. Doust and A. Weston,
\href{https://arxiv.org/abs/0705.0411}{Enhanced negative type for finite metric trees},
arXiv:0705.0411.
\bibitem{E}
E. Ercan,
\emph{Stationary entropy, transport of white noise and critical random matching on the line},
manuscript, 2027.
\bibitem{ES}
P. Erd\H os and A. H. Stone,
\emph{On the structure of linear graphs},
Bull. Amer. Math. Soc. \textbf{52} (1946), 1087--1091.
\bibitem{Fang}
W. Fang, W. Gao, Y. Gao, F. Gong, G. Jing, Z. Li, Y. Shao and L. Zhang,
\href{https://doi.org/10.1007/s10587-016-0299-1}{\emph{Rational realization of the minimum ranks of nonnegative sign pattern matrices}},
Czechoslovak Math. J. \textbf{66} (2016), 895--911.
\bibitem{GP}
D. Foreman-Mackey, E. Agol, S. Ambikasaran and R. Angus, \href{https://arxiv.org/abs/1703.09710}{Fast and scalable Gaussian process modeling with applications to astronomical time series}, Astron. J. \textbf{154} (2017), 220.
\bibitem{HS}
J. Hartikainen and S. S\"arkk\"a, \href{https://doi.org/10.1109/MLSP.2010.5589113}{Kalman filtering and smoothing solutions to temporal Gaussian process regression models}, IEEE Int. Workshop on Machine Learning for Signal Processing (2010).
\bibitem{HL}
C. Huang and A. Li,
\href{https://arxiv.org/abs/2201.12856}{The circular Mat\'ern covariance function and its link to Markov random fields on the circle},
arXiv:2201.12856.
\bibitem{vNS}
J. von Neumann and I. J. Schoenberg, \href{https://doi.org/10.1090/S0002-9947-1941-0004644-8}{Fourier integrals and metric geometry}, Trans. Amer. Math. Soc. \textbf{50} (1941), 226--251.
\bibitem{Slack}
J. Gouveia, A. Macchia, R. R. Thomas and A. Wiebe,
\href{https://doi.org/10.1137/18M1233649}{\emph{The slack realization space of a polytope}},
SIAM J. Discrete Math. \textbf{33} (2019), 1637--1653.
\bibitem{KST}
T. K\H ov\'ari, V. T. S\'os and P. Tur\'an,
\emph{On a problem of K. Zarankiewicz},
Colloq. Math. \textbf{3} (1954), 50--57.
\bibitem{RG}
J. Richter-Gebert and G. M. Ziegler,
\href{https://arxiv.org/abs/math/9510217}{\emph{Realization spaces of 4-polytopes are universal}},
Bull. Amer. Math. Soc. (N.S.) \textbf{32} (1995), 403--412.
See also J. Richter-Gebert, \emph{Realization Spaces of Polytopes},
Lecture Notes in Math. \textbf{1643}, Springer, 1996.
\end{thebibliography}
\end{document}